\documentclass[11pt,reqno,letterpaper]{amsart}

\usepackage[
  letterpaper,
  textwidth=6.5in,
  textheight=9.44in,
  centering,
  headheight=13pt,
  headsep=17pt,
  footskip=26pt
]{geometry}

\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amssymb}
\usepackage[expansion=false]{microtype}

\usepackage{tikz}

\definecolor{evergreen}{HTML}{005634}
\definecolor{cranberry}{HTML}{C32139}
\definecolor{slate}{HTML}{475363}

\usepackage[hidelinks]{hyperref}

\hypersetup{
  pdfauthor={Scott Duke Kominers},
  pdftitle={Interleaved Laced Cups and Convex Polygons},
  pdfsubject={Extremal combinatorics and discrete geometry},
  pdfkeywords={
    Cups and caps, Erdos-Szekeres theorem, convex polygons, ordered paths
  }
}

\newtheorem{theorem}{Theorem}
\newtheorem*{configresults}{%
  Theorems~\ref{thm:polygon-count} and~\ref{thm:interleaved-cups}
  for configurations%
}
\newtheorem{observation}[theorem]{Observation}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{lemma}[theorem]{Lemma}

\theoremstyle{remark}
\newtheorem{example}{Example}
\newtheorem{remark}{Remark}

\newcommand{\ETV}{Erd\H os--Tuza--Valtr}
\DeclareMathAlphabet{\edgelabel}{OT1}{lmss}{bx}{n}
\newcommand{\labone}{\edgelabel{1}}
\newcommand{\labtwo}{\edgelabel{2}}

\title[Interleaved Laced Cups]{Interleaved Laced Cups and Convex Polygons}

\author{Scott Duke Kominers}
\address{Harvard Business School, Department of Economics and Center of
  Mathematical Sciences and Applications, Harvard University, and
  a16z Frontier Research}
\email{kominers@fas.harvard.edu}

\date{December 25, 2026}


\begin{document}

\frenchspacing

\begin{abstract}
  We show that $\binom{d}{2}+k$ planar points in general position with
  no $4$-cap determine at least $\binom{k}{2}$ convex $(d+1)$-gons.
  If moreover the points contain no $(d+1)$-cup, we find $k$ interleaved
  laced $d$-cups, proving a conjecture of Baek. In fact, we can arrange
  these cups as the rows of an array whose columns are also cups, which
  moreover are laced whenever $k\ge2$.
\end{abstract}

\maketitle

\section{Introduction}
\label{sec:introduction}

Let $S$ be a finite set of points in the plane in \emph{general
position}, i.e., with distinct $x$-coordinates and no three points
collinear. We write $p<q$ if $p$ lies to the left of $q$. A sequence
$p_1,\ldots,p_d$ of points of $S$ is thus \emph{increasing} in the
order $<$ if their $x$-coordinates increase strictly, that is, if
$p_1<\cdots<p_d$. We often write $p_1\cdots p_d$ for such a sequence.

An increasing sequence of $d$ points is a \emph{$d$-cup} if the slopes
of the segments joining consecutive points increase strictly and a
\emph{$d$-cap} if they decrease strictly. (Singletons and pairs are both
cups and caps.) Throughout, we count each set of $m$ points in convex
position as one convex $m$-gon, even if it encloses other points.

Suppose $S$ contains no $4$-cap. By the cups--caps theorem of Erd\H os
and Szekeres~\cite{ErdosSzekeres1935}, $\binom{d}{2}+1$ points
guarantee a $d$-cup. Baek~\cite[Theorem~1.6]{Baek2025} showed that
one more point guarantees a convex $(d+1)$-gon, settling a case of
the \ETV\ conjecture~\cite{ErdosTuzaValtr1996}. Here, we give a
quadratic lower bound in the number of points beyond $\binom{d}{2}$.

\begin{theorem}
  \label{thm:polygon-count}
  Let $d\ge2$ and $k\ge1$. Let $S$ be a set of at least
  $\binom{d}{2}+k$ planar points in general position with no $4$-cap.
  Then $S$ determines at least $\binom{k}{2}$ convex $(d+1)$-gons.
\end{theorem}

For $d\ge3$ the bound is sharp at $k=2$. Thus $\binom{d}{2}+3$ points
are necessary and sufficient to guarantee two such polygons, and
already guarantee three (Corollary~\ref{cor:polygon-thresholds}).

En route to Theorem~\ref{thm:polygon-count}, we prove Baek's
conjecture~\cite[Conjecture~5]{Baek2025} that when there is no
$(d+1)$-cup, there are $k$ interleaved laced $d$-cups, as defined
below. In fact, we show that we can arrange these cups as the rows
of an array whose columns are also cups, laced whenever $k\ge2$.

One way to complete a $d$-cup to a convex $(d+1)$-gon is to find a
point horizontally between its endpoints and above the chord joining
them. To recognize such a point, we use two auxiliary cups, one ending
where the given cup starts and the other starting where it ends.

For $d\ge2$, a $d$-cup $C$ from $p$ to $q$ is called \emph{laced} if
there are cups $A$ ending at $p$ and $B$ starting at $q$ with
$|A|+|B|=d$, as in Baek's proofs~\cite[Lemmas~5.4 and~5.8]{Baek2025}.
We call $A$ and $B$ the \emph{left wing} and \emph{right wing} of $C$
(Figure~\ref{fig:lacing-interleaving}). The lengths $|A|$ and $|B|$
count points, including $p$ and $q$, respectively. Either wing may
consist of the shared endpoint alone.

A set of $k$ cups $C_i$ with \emph{starts} $p_i$ and \emph{ends} $q_i$
is \emph{interleaved}~\cite[Definition~4.4]{Baek2025} if we can index
them so that
\begin{equation}
  \label{eq:interleaving}
  p_1 < \cdots < p_k \le q_1 < \cdots < q_k.
\end{equation}
Note that interleaving constrains only the endpoints, and the last
start may coincide with the first end.

\begin{theorem}
  \label{thm:interleaved-cups}
  Let $d\ge2$ and $1\le k\le d$ and let $S$ consist of at least
  $\binom{d}{2}+k$ planar points in general position with no $4$-cap
  and no $(d+1)$-cup. There is a $k\times d$ array of points of $S$,
  with repetitions allowed, whose rows and columns are increasing and
  such that:
  \begin{enumerate}
    \item The rows are interleaved laced $d$-cups.
    \item The columns are $k$-cups and are also laced when $k\ge2$.
  \end{enumerate}
\end{theorem}

Here a $k\times d$ \emph{array} of points of $S$ is a family
$(v_{i,r})_{1\le i\le k,\,1\le r\le d}$ of elements of $S$, with each
row and column read in increasing order of the varying index. The
bound $k\le d$ is automatic, since the cups--caps theorem gives
$|S|\le\binom{d+1}{2}=\binom{d}{2}+d$ under the two exclusion
hypotheses~\cite{ErdosSzekeres1935}.

\begin{figure}[t]
  \centering
  \begin{tikzpicture}[
    x=27pt,
    y=6.5pt,
    font=\small,
    inner sep=1.5pt,
    line cap=round,
    line join=round
  ]
    \foreach \panel in {0,1} {
      \begin{scope}[xshift=\panel*232pt]
        \foreach \i/\y in {
          1/3,2/-2.45,3/-.90,4/1.65,5/-5.8,6/-7.25,7/1.3,8/3.85
        } {
          \coordinate (v\i) at (\i,\y);
        }

        \draw[evergreen,line width=1.4pt]
          (v3) -- (v5) -- (v6) -- (v7);

        \ifnum\panel=0
          \draw[slate,line width=1.05pt]
            (v1) -- (v3) node[pos=.45,above=3pt] {$A$};
          \draw[slate,line width=1.05pt]
            (v7) -- (v8) node[pos=.55,above=3pt] {$B$};

          \node[above=2pt] at (v1) {$1$};
          \node[below=8pt] at (v3) {$p\,{=}\,3$};
          \node[above=2pt] at (v4) {$4$};
          \node[above left=2pt] at (v7) {$q\,{=}\,7$};
          \node[evergreen] at (5.45,-3.15) {$C$};
        \else
          \draw[cranberry,line width=1.35pt,densely dashed]
            (v1) -- (v2) -- (v3) -- (v4);

          \node[above=2pt] at (v1) {$p_1\,{=}\,1$};
          \node[below=8pt] at (v3) {$p_2\,{=}\,3$};
          \node[above=2pt] at (v4) {$q_1\,{=}\,4$};
          \node[above=2pt] at (v7) {$q_2\,{=}\,7$};
          \node[cranberry] at (2.42,2.32) {$C_1$};
          \node[evergreen] at (5.45,-3.15) {$C_2$};
        \fi

        \foreach \i in {1,...,8} {
          \fill (v\i) circle[radius=1.8pt];
        }
        \foreach \i in {2,5,6} {
          \node[below=2pt] at (v\i) {$\i$};
        }
        \node[above=2pt] at (v8) {$8$};
      \end{scope}
    }
  \end{tikzpicture}
  \caption{\textit{Lacing and interleaving.}
    On the left, $C=3567$ has wings $A=(1,3)$ and $B=(7,8)$.
    On the right, $C_1$ and $C_2=C$ interleave since
    $p_1<p_2<q_1<q_2$.}
  \label{fig:lacing-interleaving}
\end{figure}

\smallskip
\noindent
\begin{minipage}{.735\linewidth}
  The second panel of Figure~\ref{fig:lacing-interleaving} and the
  array at right illustrate Theorem~\ref{thm:interleaved-cups} for
  $d=4$ and $k=2$: The eight points have no $4$-cap or $5$-cup.
  The rows list the points of the red cup $C_1$ and the green cup
  $C_2$. Each column is an increasing pair, with the two points as
  singleton wings.
\end{minipage}\hfill
\begin{minipage}{.25\linewidth}
  \centering
  $\begin{array}{c|cccc}
    \color{cranberry}C_1 & 1 & 2 & 3 & 4 \\
    \color{evergreen}C_2 & 3 & 5 & 6 & 7
  \end{array}$
\end{minipage}

\smallskip

We choose the wings from all eight points. Since $C_1$ starts at
the first point, its left wing is the singleton $1$. Its right wing
must start at $4$ and have three points, so we can take $(4,5,6)$.
The left panel shows the wings $(1,3)$ and $(7,8)$ of $C_2$. Thus
$8$ belongs to a wing even though it occurs in neither row of the
array.

Baek~\cite[Theorem~5.9]{Baek2025} found two interleaved laced
$d$-cups for $k=2$ and a symmetric array for
$k=d$~\cite[\S4]{Baek2025}. In a symmetric array, rows $i$ and $j$
share the point $v_{i,j}=v_{j,i}$. For $k<d$, by contrast, the
position of a shared point can vary. In
Figure~\ref{fig:lacing-interleaving}, for instance, point $3$ comes
third in row $1$ and first in row $2$. Our construction still controls
the \emph{order} of intersections. As we read along a row, we encounter
the other rows it meets in increasing order of their indices. The same
holds for columns (Corollary~\ref{cor:intersection-order}).

\subsection*{Outline of the proofs}

The bound $\binom{k}{2}$ in Theorem~\ref{thm:polygon-count} suggests
finding $k$ cups and forming a different polygon from each pair.

\smallskip
\noindent\textit{From interleaved cups to polygons.}
In Figure~\ref{fig:adjoining-apex}, point $4$, the end of $C_1$,
completes $C_2$ to a pentagon. In general, an \emph{apex} for a
$d$-cup $C$ from $p$ to $q$ is a point $x$ with $p<x<q$ above the
chord $pq$. Adjoining $x$ to $C$ gives the convex $(d+1)$-gon
$(C,x)$ with lower hull $C$ and upper hull $pxq$.

\begin{figure}[htbp]
  \centering
  \begin{tikzpicture}[
    x=27pt,
    y=6.5pt,
    font=\small,
    inner sep=1.5pt,
    line cap=round,
    line join=round
  ]
    \foreach \panel in {0,1} {
      \begin{scope}[xshift=\panel*232pt]
        \foreach \i/\y in {
          1/3,2/-2.45,3/-.90,4/1.65,5/-5.8,6/-7.25,7/1.3,8/3.85
        } {
          \coordinate (v\i) at (\i,\y);
        }

        \ifnum\panel=0
          \draw[slate,densely dotted,line width=1pt]
            (v3) -- (v7);

          \node[above=3pt] at (v4) {$x\,{=}\,4$};
          \node[above=2pt] at (v7) {$q\,{=}\,7$};
          \node[below=7pt] at (v3) {$p\,{=}\,3$};
        \else
          \fill[evergreen!10]
            (v3) -- (v5) -- (v6) -- (v7) -- (v4) -- cycle;
          \draw[cranberry,densely dashed,line width=1.35pt]
            (v3) -- (v4) -- (v7);

          \node[cranberry,above=4pt] at (v4) {apex $4$};
          \node[above=2pt] at (v7) {$7$};
          \node[below=7pt] at (v3) {$3$};
        \fi

        \draw[evergreen,line width=1.4pt]
          (v3) -- (v5) -- (v6) -- (v7);
        \node[evergreen] at (5.45,-3.15) {$C_2$};

        \foreach \i/\pos in {1/above,2/below,8/above} {
          \fill[slate] (v\i) circle[radius=1.8pt]
            node[\pos=2pt] {$\i$};
        }
        \foreach \i in {3,5,6,7} {
          \fill (v\i) circle[radius=1.8pt];
        }
        \foreach \i in {5,6} {
          \node[below=2pt] at (v\i) {$\i$};
        }

        \ifnum\panel=0
          \fill (v4) circle[radius=1.8pt];
        \else
          \fill[cranberry] (v4) circle[radius=2.2pt];
        \fi
      \end{scope}
    }
  \end{tikzpicture}
  \caption{\textit{Adjoining an apex.} On the left, point $4$ lies
    above the dotted chord joining the endpoints of $C_2$. On the
    right, adjoining $4$ to $C_2$ gives the shaded pentagon $(C_2,4)$
    with lower hull $3567$ and upper hull $347$.}
  \label{fig:adjoining-apex}
\end{figure}

The wings let us test a candidate $x$~\cite[Lemma~5.4]{Baek2025}.
In Figure~\ref{fig:adjoining-apex}, appending $4$ to the left wing
$13$ and prepending it to the right wing $78$ both give cups.
Whenever $x$ extends both wings in this way, placing it between them
gives $d+1$ points with only the triple $pxq$ left to check. If $pxq$
is a cap, then $x$ is an apex. Otherwise we have a $(d+1)$-cup.

The absence of a $4$-cap gives an \emph{extension rule}: For $u<v$,
either we can append $v$ to every cup ending at $u$ or we can prepend
$u$ to every cup starting at $v$. Otherwise two caps $auv$ and $uvb$
would give a $4$-cap.

Theorem~\ref{thm:interleaved-cups} implies the special case of
Theorem~\ref{thm:polygon-count} in which $S$ contains no $(d+1)$-cup.
Indeed, take the $k$ interleaved laced cups $C_1,\ldots,C_k$ supplied
by Theorem~\ref{thm:interleaved-cups}. If $p_k<q_1$, then
$p_i<p_j<q_i<q_j$ for $i<j$.

We apply the extension rule first to $p_i,p_j$. Since we cannot
prepend $p_i$ to $C_j$, we can append $p_j$ to the left wing of $C_i$.
Likewise, since we cannot append $q_j$ to $C_i$, we can prepend $q_i$
to the right wing of $C_j$. Applying the rule once more to $p_j,q_i$
now lets us extend either both wings of $C_i$ by $p_j$ or both wings
of $C_j$ by $q_i$.

In either case we have an apex, since the alternative would be a
$(d+1)$-cup. The lower hull identifies one cup and the apex the other,
giving $\binom{k}{2}$ distinct polygons.

If $p_k=q_1=z$, then an apex at $z$ no longer identifies a unique
cup. But we now have a $d$-cup ending at $z$ and another starting
there. Since neither can be lengthened, the extension rule forces
every cup lying entirely to one side of $z$ to extend toward $z$.

We may thus delete $z$ and apply Theorem~\ref{thm:interleaved-cups}
again. Each of the $k-1$ new $d$-cups must straddle $z$, and $z$
extends both its wings. Thus $z$ is an apex for each of these cups.
Induction counts the polygons avoiding $z$; we give the argument at
the start of Section~\ref{sec:counting-polygons}.

\medskip
\noindent\textit{Building the array in Theorem~\ref{thm:interleaved-cups}.}
To prove Theorem~\ref{thm:interleaved-cups}, we successively sort pairs
of rows by putting the earlier point in each column in one row and the
later point in the other. Sorting planar cups directly can create a
cap, even when there is no $(d+1)$-cup
(Example~\ref{ex:sorting-planar-cups}).

We keep the horizontal order of the points but assign them distinct
auxiliary heights $h$, chosen so that every increasing sequence that
rises to a peak and then falls is a cup in the original plane. The
heights need not follow the order of the points' $y$-coordinates;
see Figure~\ref{fig:sorting-by-position}. On any $\binom{d}{2}+1$
points, Lemma~\ref{lem:laced-path} gives a $d$-point row and two
wings, each rising and then falling in height.

\begin{figure}[htbp]
  \centering
  \begin{tikzpicture}[
    x=19.5pt,
    y=8.8pt,
    font=\small,
    inner sep=1pt,
    line cap=round,
    line join=round
  ]
    \foreach \panel in {0,1} {
      \begin{scope}[xshift=\panel*239pt]
        \foreach \i/\h in {
          1/5,2/4,3/7,4/3,5/6,6/8,7/1,8/2,9/9
        } {
          \coordinate (a\i) at (\i,\h);
        }

        \draw[->,slate!70]
          (.25,-.45) -- (9.55,-.45) node[right] {$x$};
        \draw[->,slate!70]
          (.25,-.45) -- (.25,9.5) node[above] {$h$};

        \ifnum\panel=0
          \draw[cranberry,densely dashed,line width=1.35pt]
            (a2) -- (a3) -- (a4) -- (a8);
          \draw[
            evergreen,
            preaction={draw=white,line width=3.3pt},
            line width=1.35pt
          ]
            (a1) -- (a5) -- (a6) -- (a7);

          \def\XX{X}
          \def\YY{Y}
        \else
          \draw[cranberry,densely dashed,line width=1.35pt]
            (a1) -- (a3) -- (a4) -- (a7);
          \draw[
            evergreen,
            preaction={draw=white,line width=3.3pt},
            line width=1.35pt
          ]
            (a2) -- (a5) -- (a6) -- (a8);

          \def\XX{U}
          \def\YY{W}
        \fi

        \node[cranberry] at (2.44,8.55) {$\XX$};
        \node[evergreen] at (6.63,9.4) {$\YY$};

        \foreach \i/\pos in {1/above,2/below,3/above,4/below,
														 5/above,6/above,7/below,8/right} {
          \fill (a\i) circle[radius=1.7pt]
            node[\pos=2.0pt] {$\i$};
        }
        \fill[slate!65] (a9) circle[radius=1.6pt]
          node[left=2pt] {$9$};

        \begin{scope}[x=21pt,y=-13pt,shift={(2.57,-9.8)}]
          \fill[slate!12,rounded corners=2pt]
            (1.52,-.52) rectangle (3.48,1.52);

          \node[cranberry] at (.02,0) {$\XX$};
          \node[evergreen] at (.02,1) {$\YY$};
          \draw[slate!60] (.49,-.42) -- (.49,1.42);

          \foreach \j/\l/\r in {1/2/1,2/3/5,3/4/6,4/8/7} {
            \ifnum\panel=0
              \node at (\j,0) {$\l$};
              \node at (\j,1) {$\r$};
            \else
              \pgfmathtruncatemacro{\u}{min(\l,\r)}
              \pgfmathtruncatemacro{\w}{max(\l,\r)}
              \node at (\j,0) {$\u$};
              \node at (\j,1) {$\w$};
            \fi }
        \end{scope}
      \end{scope}
    }

    \draw[->,slate,line width=.65pt]
      (9.1,13.71) -- (12.9,13.71)
      node[midway,above=2pt] {Sort};
  \end{tikzpicture}
  \caption{\textit{Sorting two rows by horizontal position.}
    The numbers give the order from left to right. The earlier point
    is higher in column $1$ and lower in column $4$. Sorting exchanges
    the entries in these two columns. In the shaded columns, where the
    rows reach their peaks, $X$ already has the earlier point.}
  \label{fig:sorting-by-position}
\end{figure}

Take two such rows. In a column with entries $u<v$, follow the row
containing $u$ through $u$ and switch to the other row at $v$,
following it to its end. These $d+1$ points cannot form a cup, so
their heights must have a \emph{valley} (a fall followed by a rise).
Since neither row has a valley, it must occur at $u$ or $v$. A rise
from $u$ to $v$ puts $u$ past its row's peak, and a fall puts $v$
before its row's peak.

Thus while both rows climb, the earlier point is higher. Between the
peak columns, the row that peaks first stays weakly to the left.
While both descend, the earlier point is lower. Sorting keeps the two
middle segments intact and takes minima and maxima of heights on
either side, preserving the rise and fall.
Section~\ref{sec:sorting-paths} shows how to retain wings of the same
shape.

Starting with any such row, sort it successively with all the others,
each time keeping the later entry in every column. The resulting row
$M$ simultaneously attains the rightmost possible entry in each column.

Take $M$ as the last row of the array. For each column $r$, delete
$M_r$ and apply induction. We obtain $k-1$ rows whose entries in
column $r$ all lie strictly to the left of $M_r$. This gives us $d$
arrays, one for each column. Sorting corresponding rows, this time
keeping the earlier entries, combines all $d$ sets of inequalities
in a single array.

Each column is a cup, since a valley would put its middle point both
before and after its row's peak. The rows interleave, since otherwise
the extension rule would lengthen the first or last row.

\medskip
\noindent\textit{Returning to the count.}
The exclusion of $(d+1)$-cups entered the sorting argument when we
switched from one row to another. Without this exclusion, the
resulting path need not have a valley. But a switch that produces no
valley gives a $(d+1)$-cup, precisely one of the polygons we want to
count.

Thus, if sorting two rows fails to give two laced rows of the required
shape, we obtain a polygon instead.

Since the wing argument compares only endpoints, we no longer need to
put the rows in the same order in every column. Instead, we match $k$
distinct starts to $k$ distinct ends by laced rows of the same shape
as before. We choose the matching so that no two rows ending out of
order can exchange ends. Sorting would exchange them, so each such
pair gives a $(d+1)$-cup.

For rows ending in order, if $q_i<p_j$, the extension rule lengthens
one cup. For interleaved pairs the wing test gives an apex or a cup.
Section~\ref{sec:counting-polygons} shows how to recover the pair from
the polygon when all endpoints are distinct.

A shared endpoint can serve twice as an apex
(Section~\ref{subsec:shared-apex}). Again we count at least $k-1$
polygons through it and induct after deleting it.

\section{Configurations and laced paths}
\label{sec:configurations}

The wing argument uses only the order of the points and which triples
are cups; thus, we prove both theorems in this more general setting.
Let $V$ be a finite linearly ordered set. Following
Baek~\cite[Definitions~2.1--2.2]{Baek2025}, a \emph{configuration} $P$
on $V$ assigns each increasing triple of vertices one of two types,
cup or cap. Comparing slopes in a planar set $S$ gives a configuration
$P_S$ on $S$. We also allow assignments that do not arise in the plane.

In $P$ an increasing sequence is a cup if all its consecutive triples
are cups, and likewise for caps (cf.~\cite{FoxPachSudakovSuk2012}).
Singletons and pairs are both cups and caps. The definitions of
\emph{wings}, \emph{lacing}, and \emph{interleaving} carry over
unchanged. For $V'\subseteq V$, the \emph{induced configuration}
$P[V']$ inherits the order and triple types on $V'$. A cup laced in
$P[V']$ must have both wings in $V'$.

To extend Theorem~\ref{thm:polygon-count} to configurations, suppose
$S$ has no $4$-cap. The upper hull of a convex polygon is a cap, so
it has just one or two edges. Thus a convex $(d+1)$-gon in $S$ is
either a $(d+1)$-cup or a $d$-cup with an apex; its vertices determine
both hulls uniquely.

Accordingly, a \emph{weak $(d+1)$-gon} in a configuration $P$ with
no $4$-cap is either a $(d+1)$-cup or a pair $(C,x)$ consisting of a
$d$-cup $C$ and an apex $x$ for it~\cite{BaekBalko2026}
(see also~\cite[Definition~2.4]{Baek2025}). For a cup $C$ with
endpoints $p,q$ this means $p<x<q$ and $pxq$ is a cap. We count each
cup or pair once. Its vertices are the points of the cup together
with the apex, if present.

In a general configuration---unlike in a planar point set---the apex
can belong to the cup. On $1<2<3<4$, let $124$ be the only cap
triple. Then $123$ and $234$ are cups, so $C=(1,2,3,4)$ is a $4$-cup.
Since $124$ is a cap, $(C,2)$ is a weak pentagon on four points.

\begin{configresults}
  Let $d\ge2$ and $k\ge1$. Let $P$ be a configuration on $V$ with
  $|V|\ge\binom{d}{2}+k$ and no $4$-cap. Then $P$ determines at least
  $\binom{k}{2}$ weak $(d+1)$-gons. If $k\le d$ and $P$ also contains
  no $(d+1)$-cup, then there is a $k\times d$ array of vertices of $V$
  with all the properties stated in Theorem~\ref{thm:interleaved-cups}.
\end{configresults}

\medskip
\noindent\textit{Labels from caps.}
We encode the extension rule of Section~\ref{sec:introduction} by
labeling pairs of vertices. We write the labels $\labone$ and
$\labtwo$ in bold to distinguish them from point numbers. In the
complete graph on $V$, direct each \emph{edge} $xy$ from $x$ to $y$
for $x<y$. A \emph{path} is a nonempty increasing sequence of vertices.
Its \emph{length} is its number of vertices. A path of length $d$ is a
\emph{$d$-path}. We write $xC$ and $Cy$ for the paths obtained by
prepending an earlier vertex $x$ or appending a later vertex $y$ to
a path $C$.

For a configuration $P$ on $V$ with no $4$-cap, define the
\emph{cap labels}~\cite[Theorem~3.2]{Baek2025} by
\[
  \lambda_P(xy) =
  \begin{cases}
    \labtwo & \text{if $xyz$ is a cap in $P$ for some $z>y$,} \\
    \labone & \text{otherwise.}
  \end{cases}
\]
The label indicates the side on which we can extend a
cup~\cite[Corollary~4.1]{Baek2025}. If $xy$ has label $\labone$, we
can prepend $x$ to any cup starting at $y$, since no cap begins with
$xy$. If $xy$ has label $\labtwo$, we can append $y$ to any cup
ending at $x$. Indeed, a cap $wxy$ together with the cap $xyz$ would
give a $4$-cap $wxyz$. Both extensions may be possible.

For any labeling by $\labone$ and $\labtwo$, call an edge with label
$i$ an \emph{$i$-edge}. A path has a \emph{drop} at $y$ if the
consecutive edges $xy,yz$ have labels $\labtwo,\labone$. A path with
no drop is \emph{admissible} for that labeling. Its edges form a run
of $\labone$-edges followed by a run of $\labtwo$-edges, either of
which may be empty. Prepending a $\labone$-edge or appending a
$\labtwo$-edge preserves admissibility.

Under the cap labels every cap $xyz$ forces a drop. Indeed, $xy$
begins a cap and $yz$ cannot begin another. Thus every admissible path
is a cup. The converse can fail. In the four-point example above,
$123$ is a cup, but $12$ begins the cap $124$ and $23$ begins no cap.
Thus the labels drop at $2$.

\medskip
\noindent\textit{Inserting a point between the wings.}
For a $d$-cup $C$ with wings $A,B$ and a vertex $x$ between them,
write $AxB$ for the sequence listing $A$, then $x$, then $B$. When
$(d+1)$-cups are excluded, extending both wings by $x$ forces $x$ to
be an apex. In the general case we can also count $AxB$ if it is a
cup. Under the label conditions below, admissible wings let us locate
$x$ in that cup.

\begin{samepage}
  \begin{observation}
    \label{obs:wing-insertion}
    Let $C$ be a $d$-cup from $p$ to $q$ with wings $A,B$ of total
    length $d$ in a configuration $P$ with no $4$-cap. Suppose
    $p<x<q$ and the cap labels of $px,xq$ are $\labtwo,\labone$,
    respectively. If $pxq$ is a cap, then $(C,x)$ is a weak
    $(d+1)$-gon. If $pxq$ is a cup, then $AxB$ is a $(d+1)$-cup
    with a drop at $x$. When the wings are admissible this is its
    only drop.
  \end{observation}
\end{samepage}

\begin{proof}
  If $pxq$ is a cap, $x$ is an apex by definition. Otherwise append
  $x$ to $A$ along the $\labtwo$-edge $px$ and prepend $x$ to $B$
  along the $\labone$-edge $xq$. Every consecutive triple in $AxB$
  lies in one of the cups $Ax$ and $xB$ except for $pxq$, itself a
  cup. Thus $AxB$ is a cup of length $|A|+1+|B|=d+1$. The labels
  drop at $x$. Admissible wings make $Ax$ and $xB$ admissible,
  ruling out further drops.
\end{proof}

To count a different polygon for each pair of cups in
Section~\ref{sec:counting-polygons}, we will need to recover the pair
from the polygon. Suppose we have $k$ laced $d$-cups with $2k$
distinct endpoints and apply Observation~\ref{obs:wing-insertion} to
one of them and an endpoint of another.

In $(C,x)$ we are given $C$, and only one chosen cup has endpoint
$x$. In $AxB$, if the wings are admissible, the unique drop locates
$x$. Its neighbors are the endpoints $p,q$ of $C$. Thus we can
recover both cups in this case as well.

\medskip
\noindent\textit{Finding one laced path.}
We also want $C$ itself to be admissible. Then prepending a
$\labone$-edge or appending a $\labtwo$-edge gives a cup with no
drop, so we can distinguish these extensions from insertions between
the wings.

To handle both the cap labels and the height labels of
Section~\ref{sec:sorting-paths}, we work with any labeling $\lambda$
of the edges of $V$ by $\labone$ and $\labtwo$, keeping these labels
fixed when deleting vertices.

We generalize lacing by using admissible paths in place of cups. For
$d\ge2$, an admissible $d$-path from $p$ to $q$ is \emph{laced} if it
has two admissible \emph{wings}, a path $A$ ending at $p$ and a path
$B$ starting at $q$, with $|A|+|B|=d$. For the cap labels, every
laced admissible path is a laced cup. The converse fails even in the
four-point example above. The cup $123$ has wings $1$ and $34$ but a
drop at~$2$.

We adapt Baek's induction~\cite[Lemma~5.8 and Theorem~5.9]{Baek2025}
to allow longer admissible paths.

\begin{lemma}
  \label{lem:laced-path}
  Let $d\ge2$ and $|V|>\binom{d}{2}$. For every labeling $\lambda$
  of the edges of $V$ by $\labone$ and $\labtwo$, there is a laced
  admissible $d$-path.
\end{lemma}

\begin{proof}
  We induct on $d$. For $d=2$ any pair has singleton wings. Fix
  $d\ge3$. Assume that every finite linearly ordered set of more
  than $\binom{d-1}{2}$ vertices, with any edge labeling by $\labone$
  and $\labtwo$, contains a laced admissible $(d-1)$-path.

  We set aside some vertices to help extend the path given by
  induction. Let $L(v)$ be the maximum length of an admissible path
  ending at $v$, computed throughout on the full set $V$. For each
  $\ell\in\{1,\ldots,d-1\}$ attained by $L$, set aside the first
  vertex $u$ with $L(u)=\ell$.

  Each remaining vertex $v$ with $L(v)<d$ now has an earlier vertex
  $v^*$ set aside for it with $L(v^*)=L(v)$. The edge $v^*v$ must
  have label $\labone$, since a $\labtwo$-edge would let us append
  $v$ to a longest admissible path ending at $v^*$, giving
  $L(v)>L(v^*)$. Thus we can prepend $v^*$ to any admissible path
  starting at $v$.

  The remaining set $V'$ has more than
  $\binom{d}{2}-(d-1)=\binom{d-1}{2}$ vertices. Apply the inductive
  hypothesis to $V'$ with its inherited labels. We obtain a laced
  admissible $(d-1)$-path $C$ from $x$ to $y$ and wings $A,B$, all
  in $V'$, with $|A|+|B|=d-1$. Let $z\le x$ be the start of $A$.

  If $L(x)<d$ and $L(z)<d$, prepend $x^*$ to $C$ and $z^*$ to $A$.
  The new path $x^*C$ has length $d$. We need a left wing of length
  $|A|+1$ ending at the new start $x^*$. The path $z^*A$ has the
  right length but ends at $x$. Since $L(x^*)=L(x)\ge |A|+1$, we
  can take the last $|A|+1$ vertices of a longest admissible path
  ending at $x^*$. Together with $B$ this gives wings of total
  length $d$.

  Otherwise an admissible path of length at least $d$ ends at $x$
  or $z$. The $d-1$ vertices immediately preceding its last vertex
  along this path form an admissible path $D$ ending at some $w<x$.
  The edge $wx$ lets us extend one of $C,D$ and use the other as a
  wing. If $wx$ has label $\labone$, take $wC$ with left wing $D$.
  If it has label $\labtwo$, take $Dx$ with right wing $C$. In
  either case the other wing is a singleton.
\end{proof}

\begin{corollary}[Deletion]
  \label{cor:vertex-deletion}
  Let $d\ge2$, $k\ge1$, and $|V|\ge\binom{d}{2}+k$. For any fixed
  labeling by $\labone$ and $\labtwo$, deleting fewer than $k$
  vertices leaves a laced admissible $d$-path with both wings in the
  remaining set. In particular, every set meeting all laced admissible
  $d$-paths in $V$ has at least $k$ vertices.
\end{corollary}

\begin{proof}
  More than $\binom{d}{2}$ vertices remain. Apply
  Lemma~\ref{lem:laced-path} with the restricted labels. The same
  wings lace the path in $V$, so the deleted set misses at least
  one such path.
\end{proof}

\begin{samepage}
  \begin{remark}[Relation to Baek's argument]
    The cap labels we use here correspond to Baek's \emph{slope
    labels} in the absence of $4$-caps~\cite[Theorem~3.2]{Baek2025}.
    To obtain two interleaved cups, Baek extends two shorter cups
    and compares their new starts~\cite[Theorem~5.9]{Baek2025}.
    Our induction gives one laced path for any labeling. Choosing
    the labels from a second order lets us sort paths to obtain $k$
    rows. Baek uses wings to force an apex by excluding longer
    cups~\cite[Lemma~5.4]{Baek2025}. We also count the longer cups,
    using the drop in Observation~\ref{obs:wing-insertion} to recover
    the inserted point.
  \end{remark}
\end{samepage}

\section{Sorting paths and finding interleaved cups}
\label{sec:sorting-paths}

Lemma~\ref{lem:laced-path} gives us one laced admissible path. For
Theorem~\ref{thm:interleaved-cups} we need $k$ such paths in the
same strict order in every column. We begin by showing how sorting
combines the inequalities we need in different columns.

Write a $d$-path in $V$ as a \emph{row} $X=(X_1,\ldots,X_d)$ with
$X_1<\cdots<X_d$. To \emph{sort} two rows $X,Y$, put the earlier
entry in each column into $U$ and the later one into $W$, keeping a
common entry in both. Thus
\[
  U_r = \min\{X_r,Y_r\},\qquad W_r = \max\{X_r,Y_r\}.
\]
We compare points in the order $<$, which in the plane is the order
of their $x$-coordinates. The points stay fixed. Only the way we join
them into paths can change. In Figure~\ref{fig:sorting-by-position},
for instance, $U$ takes its first point $1$ from $Y$ and its next
point $3$ from $X$. Thus sorting replaces the edges $23,15$ by $13,25$.

We always have $U_r\le W_r$, with equality precisely when $X_r=Y_r$.
The advantage of sorting comes in comparing $U$ with a third row $M$.
If in each column $r$ we have $X_r<M_r$ or $Y_r<M_r$, then $U_r<M_r$
in every column, even if neither input row satisfies all the
inequalities.

For any two input rows, each sorted row is again strictly increasing.
Indeed, if $U_{r+1}=X_{r+1}$ then $U_r\le X_r<X_{r+1}=U_{r+1}$, and
if $W_r=X_r$ then $W_r=X_r<X_{r+1}\le W_{r+1}$. The same argument
applies with $X$ and $Y$ interchanged.

Strict increase alone does not ensure that a sorted row is a cup.
Even when both paths are laced and admissible for the cap labels,
an edge joining one path to the other can form a cap with a
neighboring edge (Example~\ref{ex:sorting-planar-cups}).

To control these new edges, we introduce a second linear order
$\prec$ on $V$, the \emph{height order}. The \emph{height} $h(v)$ of
a vertex $v$ is its rank in $\prec$. In the plane the height order
need not agree with the order of the $y$-coordinates. We continue to
sort by $<$.

For $u<v$, we call the edge $uv$ a \emph{rise} if $h(u)<h(v)$ and a
\emph{fall} if $h(u)>h(v)$. A path rises if its heights increase
strictly, and falls if they decrease strictly. We define the
\emph{height labels} by
\[
  \lambda_h(uv) =
  \begin{cases}
    \labone & \text{if $u\prec v$ (a rise),} \\
    \labtwo & \text{if $v\prec u$ (a fall).}
  \end{cases}
\]
A path is admissible for the height labels exactly when its heights
rise and then fall, with either part possibly empty. A drop in the
labels is a \emph{valley} in height, a fall followed by a rise.

For any choice of heights, Lemma~\ref{lem:laced-path} now gives a
$d$-path and two wings, each rising and then falling, provided
$|V|>\binom{d}{2}$. We first show how to sort such paths. We then
choose the heights to relate these paths to cups.

For any labeling, the vertex where the run of $\labone$-edges ends
and the run of $\labtwo$-edges begins on an admissible path is its
\emph{turn}. If the first run is empty the turn is the start, and if
the second is empty it is the end. With height labels the turn is
the peak. In Figure~\ref{fig:sorting-by-position}, $X$ turns in
column $2$ and $Y$ in column $3$. The sorted rows $U,W$ have the same
turns, respectively.

Figure~\ref{fig:path-turns} illustrates what happens when the rows
meet. The first row starts with $2,3,5$, of heights $10,12,9$, so it
turns at $3$. The second turns at $10$. At their common vertex $8$
the first row is falling and the second is rising.

\begin{figure}[htbp]
  \centering
  \begin{tikzpicture}[
    x=23.5pt,
    y=-14pt,
    font=\small,
    inner sep=1pt
  ]
    \node[anchor=east,text=slate] at (0.32,0) {Point};
    \node[anchor=east,text=slate] at (0.32,1) {Height};

    \foreach \a/\b in {1/1,2/3,4/6,7/10,11/15} {
      \fill[slate!9,rounded corners=2pt]
        (\a-.435,-.5) rectangle (\b+.435,1.5);
    }

    \foreach \v/\h in {1/11,2/10,3/12,4/8,5/9,6/13,7/5,8/6,
											 9/7,10/14,11/1,12/2,13/3,14/4,15/15} {
      \node at (\v,0) {$\v$};
      \node[text=slate] at (\v,1) {$\h$};
    }
  \end{tikzpicture}

  \par\medskip

  \begin{tikzpicture}[
    x=32pt,
    y=-27pt,
    font=\small,
    inner sep=1pt,
    baseline=(current bounding box.center)
  ]
    \foreach \j in {1,...,5} {
      \node[text=slate,font=\footnotesize] at (\j,0) {$\j$};
    }

    \node[anchor=east,text=slate,font=\footnotesize]
      at (.61,0) {Column};

    \draw[slate!40] (.61,.36) -- (5.4,.36);
    \draw[evergreen,line width=1.4pt] (-.33,1) -- (.34,1);
    \draw[cranberry,line width=1.4pt,densely dashed]
      (-.33,2) -- (.34,2);

    \foreach \j/\u/\v in {1/2/7,2/3/8,3/5/9,4/8/10,5/12/14} {
      \node at (\j,1) {$\u$};
      \node at (\j,2) {$\v$};
    }

    \foreach \j/\a/\b in {1/\labone/\labone,
													2/\labtwo/\labone,
													3/\labtwo/\labone,
													4/\labtwo/\labtwo} {
      \draw[->,evergreen,thin]
        (\j+.28,1) -- (\j+.72,1)
        node[midway,above=1pt,font=\scriptsize] {$\a$};
      \draw[->,cranberry,thin]
        (\j+.28,2) -- (\j+.72,2)
        node[midway,above=1pt,font=\scriptsize] {$\b$};
    }

    \draw[evergreen,line width=.9pt,rounded corners=1.2pt]
      (1.76,.72) rectangle (2.24,1.28);
    \draw[cranberry,line width=.9pt,rounded corners=1.2pt]
      (3.76,1.72) rectangle (4.24,2.28);

    \foreach \i/\j in {4/1,2/2} {
      \draw[slate,line width=.65pt] (\i,\j) circle[radius=6.6pt];
    }
  \end{tikzpicture}
  \hspace{1.4em}
  \begin{tikzpicture}[
    x=14pt,
    y=6.8pt,
    font=\small,
    inner sep=1pt,
    baseline=(current bounding box.center),
    line join=round
  ]
    \draw[slate!70,->]
      (0,-.25) -- (15.75,-.25) node[right] {$<$};
    \draw[slate!70,->]
      (0,-.25) -- (0,15.7) node[above] {$\prec$};

    \foreach \v/\h/\pos in {1/11/above,4/8/below,6/13/above,
														11/1/left,13/3/below,15/15/above} {
      \fill[slate!65] (\v,\h) circle[radius=1.45pt]
        node[\pos=3pt,text=slate!80] {$\v$};
    }

    \foreach \v/\h in {2/10,3/12,5/9,7/5,8/6,9/7,10/14,12/2,14/4} {
      \coordinate (v\v) at (\v,\h);
    }

    \draw[evergreen,line width=1.35pt]
      (v2) -- (v3) -- (v5) -- (v8) -- (v12);
    \draw[cranberry,line width=1.35pt,densely dashed]
      (v7) -- (v8) -- (v9) -- (v10) -- (v14);

    \foreach \v/\pos in {2/below,3/above,5/above,7/below left,
												 8/above,9/right,10/above,12/below,14/right} {
      \fill (v\v) circle[radius=1.6pt];
      \pgfmathsetmacro{\gap}{3.25+2.25*(\v==3 || \v==8 || \v==10)}
      \node[\pos=\gap pt] at (v\v) {$\v$};
    }

    \draw[
      slate,
      line width=.8pt,
      preaction={draw=white,line width=1.85pt}
    ]
      (v8) circle[radius=4pt];

    \draw[evergreen,line width=.85pt,rounded corners=1pt]
      (v3) ++(-.26,-.53) rectangle ++(.52,1.06);
    \draw[cranberry,line width=.85pt,rounded corners=1pt]
      (v10) ++(-.26,-.53) rectangle ++(.52,1.06);
  \end{tikzpicture}
  \caption{\textit{Two paths and their turns.} The arrows at left carry
    the height labels. At right we plot each point against its height
    from the table. Boxes mark the turns and circles mark the shared
    point $8$. Example~\ref{ex:block-heights} derives these heights
    from the five shaded blocks and shows that the height labels agree
    with the cap labels.}
  \label{fig:path-turns}
\end{figure}

\medskip
\noindent\textit{Joining two rows.}
Take two admissible $d$-paths for the same labeling. In a column $r$
with entries $u<v$, join the prefix through $u$ of the row containing
$u$ to the suffix from $v$ of the other row. Since $u<v$, we obtain
an increasing sequence of $r+(d-r+1)=d+1$ vertices.

If this path is inadmissible, the drop must involve the joining edge
$uv$. A $\labone$-edge $uv$ must therefore follow a $\labtwo$-edge,
and a $\labtwo$-edge $uv$ must precede a $\labone$-edge. Thus
\begin{equation}
  \label{eq:joining-edge}
  \begin{aligned}
    uv\text{ has label }\labone
      &\ \Longrightarrow\
        u\text{ lies strictly after its row's turn}, \\
    uv\text{ has label }\labtwo
      &\ \Longrightarrow\
        v\text{ lies strictly before its row's turn}.
  \end{aligned}
\end{equation}
Joining in column $2$ of Figure~\ref{fig:path-turns} gives
$2,3,8,9,10,14$. The joining edge $38$ falls and $89$ rises. Thus
$8$ is a valley and precedes the turn at $10$ in the second row.

\begin{lemma}
  \label{lem:sorting}
  Fix a height order on $V$ and use its labels $\lambda_h$. Let $X$
  and $Y$ be laced admissible $d$-paths. Either sorting $X,Y$ gives
  two laced admissible $d$-paths, or joining the paths in some column
  gives an admissible $(d+1)$-path from the start of one to the end
  of the other.
\end{lemma}

\begin{proof}
  Suppose joining the rows in any column with distinct entries gives
  an inadmissible path. Then~\eqref{eq:joining-edge} holds in each
  such column. Let $X,Y$ turn in columns $a,b$, say $a\le b$, and
  let $U,W$ be the sorted rows.

  \smallskip
  \noindent\emph{Between the turns.}
  For $a\le r\le b$, we have $X_r\le Y_r$. Indeed, if $Y_r<X_r$,
  the edge $Y_rX_r$ could neither rise nor fall. A rise is impossible
  since $Y_r$ is at or before its turn. A fall is impossible since
  $X_r$ is at or after its turn. Thus $U_r=X_r$ and $W_r=Y_r$
  throughout this interval, including both turns.

  \smallskip
  \noindent\emph{Before and after the turns.}
  Through column $a$ both paths rise. Neither entry is past its turn,
  so~\eqref{eq:joining-edge} forces a fall between distinct entries
  in each column. The earlier point in $<$ is therefore the higher
  one in $\prec$. Thus $U$ takes the maximum height in each column
  and $W$ the minimum. Both height sequences still rise, since
  minima and maxima preserve strict increase.

  From column $b$ onward both paths fall. Neither entry is before
  its turn, so~\eqref{eq:joining-edge} forces a rise between distinct
  entries in each column. Here $U$ takes the minimum height and $W$
  the maximum, so both rows still fall. The outer intervals meet the
  middle one at columns $a$ and $b$, so the sorted rows are admissible
  and turn at $a$ and $b$, respectively.

  \smallskip
  \noindent\emph{Lacing.}
  Whenever a sorted row has the endpoints of an input row, it can use
  the same wings. The endpoint pairs change only if the intervals are
  strictly nested. In that case number the paths by their starts, so
  that $p_1<p_2<q_2<q_1$. By~\eqref{eq:joining-edge} the edge
  $p_1p_2$ falls and $q_2q_1$ rises.

  For each sorted row start with the wings of the outer path from
  $p_1$ to $q_1$. For $U$, from $p_1$ to $q_2$, prepend $q_2$ to
  the right wing. For $W$, from $p_2$ to $q_1$, append $p_2$ to the
  left wing. Each extension preserves admissibility and increases
  the total length to $d+1$. Deleting the vertex at the free end of
  the extended wing restores the required total length $d$.
\end{proof}

\medskip
\noindent\textit{Choosing the heights.}
Lemma~\ref{lem:sorting} applies to any height order. To use it for
cups, we need to relate the height labels to the cap labels. For the
configuration in Figure~\ref{fig:path-turns} we can choose heights
that reproduce the cap labels on every edge. To see what can prevent
such a choice in general, consider three vertices $x<y<z$. The edges
$xy$ and $yz$ may both have cap label $\labtwo$ while $xz$ has label
$\labone$. Yet if the height falls from $x$ to $y$ and from $y$ to
$z$, it must fall from $x$ to $z$.

Although the edge $xz$ has the wrong label, the path $xyz$ of two
$\labtwo$-edges can still account for the fall from $x$ to $z$. This
suggests a weaker requirement. Each rise should be realized by a path
of $\labone$-edges and each fall by a path of $\labtwo$-edges.

\begin{lemma}
  \label{lem:height-order}
  For every labeling $\lambda$ of the edges of $V$ by $\labone$ and
  $\labtwo$ there is a linear order $\prec$ on $V$ such that for each
  $x<y$ there is a path from $x$ to $y$ consisting of $\labone$-edges
  if $x\prec y$ and of $\labtwo$-edges if $y\prec x$.
\end{lemma}

\begin{proof}
  Process the vertices in point order $<$. Suppose inductively that
  $\prec$ has the stated property on all vertices earlier than $z$.
  If all can reach $z$ by $\labtwo$-edges, make $z$ the least element
  in $\prec$. Otherwise insert $z$ immediately after the greatest
  vertex $u$ in $\prec$ that cannot reach $z$ by $\labtwo$-edges.
  Every $v$ with $z\prec v$ can then reach $z$ by $\labtwo$-edges.

  It remains to check the vertices below $z$ in the second case. The
  edge $uz$ itself has label $\labone$. For $v\prec u$ there are two
  possibilities in the point order. If $v<u$, then the inductive
  hypothesis gives a path of $\labone$-edges from $v$ to $u$, which
  we extend by $uz$. If $u<v$, the inductive hypothesis gives a path
  of $\labtwo$-edges from $u$ to $v$. Thus $vz$ must have label
  $\labone$, since otherwise $u$ could reach $z$ by $\labtwo$-edges
  after all.
\end{proof}

\begin{remark}[Height labels in the plane]
  The height order supplied by Lemma~\ref{lem:height-order} need not
  reproduce the cap labels. In the plane, however, it has exactly the
  property we wanted in the proof outline: every path that rises and
  then falls in height is a cup in the original point set.

  Indeed, apply Lemma~\ref{lem:height-order} to the cap labels of a
  planar set $S$ with no $4$-cap. Given a path that rises and then
  falls, replace each rise by a path of $\labone$-edges and each fall
  by a path of $\labtwo$-edges. The expanded path is admissible for
  the cap labels and hence is a cup. The original path is a subsequence
  of this cup and is therefore itself a cup. To see this, note that
  deleting an interior point replaces two consecutive slopes by a
  weighted average of them, strictly between the two.
\end{remark}

\medskip
\noindent\textit{Returning to the given labels.}
There are two reasons why the preceding argument does not quite
suffice to prove our desired counting results. First, in a general
configuration a subsequence of a cup need not be a cup
(Example~\ref{ex:changing-interior-vertex}). Second, even in the plane,
knowing that a path is a cup does not tell us that it is admissible
for the cap labels. We will need this stronger conclusion to
distinguish the polygons we count.

The two theorems require different degrees of control over the path
when we return to the given labels. For
Theorem~\ref{thm:polygon-count} we can change interior vertices as
long as we keep the length and endpoints. For the array in
Theorem~\ref{thm:interleaved-cups} we must keep every entry in place.
Excluding longer paths makes this possible.

\begin{lemma}[Transfer]
  \label{lem:label-transfer}
  Let $\lambda$ be a labeling of the edges of $V$ by $\labone$ and
  $\labtwo$, and choose heights by Lemma~\ref{lem:height-order}.
  For each path $C$ admissible for $\lambda_h$ there is a path $C'$
  admissible for $\lambda$ with the same length and endpoints. If $C$
  has wings $A,B$ for $\lambda_h$, then $C'$ has wings $A',B'$ for
  $\lambda$ with the same lengths and endpoints as $A,B$, respectively.

  Suppose in addition that $d\ge2$ and there is no admissible
  $(d+1)$-path for $\lambda$. Then there is none for $\lambda_h$
  either, and on every $d$-path admissible for $\lambda_h$ the two
  labelings agree edge by edge. In particular, if $|C|=d$ we may
  take $C'=C$.
\end{lemma}

\begin{proof}
  A singleton needs no change. For each edge $xy$ of $C$,
  Lemma~\ref{lem:height-order} gives a path from $x$ to $y$ in the
  labeling $\lambda$. Its edges all have label $\labone$ if $xy$
  rises and $\labtwo$ if $xy$ falls. Expanding each edge this way
  gives an increasing sequence whose labels under $\lambda$ never
  drop.

  We shorten the expanded path one vertex at a time until $|C|$
  vertices remain. When both labels occur, delete the vertex where
  they change. Only $\labone$-edges precede the new edge and only
  $\labtwo$-edges follow it, so neither label can create a drop.
  If all labels are $\labone$, delete the penultimate vertex so the
  new edge is last. If all labels are $\labtwo$, delete the second
  vertex so the new edge is first.

  Each deletion preserves both endpoints and admissibility. This
  gives $C'$. Applying the same procedure to $A$ and $B$ gives the
  required wings $A'$ and $B'$.

  Now suppose there is no admissible $(d+1)$-path for $\lambda$.
  The first part rules one out for $\lambda_h$ as well. If $|C|=d$,
  any edge with different labels would expand to at least two edges,
  giving an admissible path whose first $d+1$ vertices contradict
  our hypothesis.
\end{proof}

\begin{samepage}
  \begin{example}[Changing an interior vertex]
    \label{ex:changing-interior-vertex}
    On $1<2<3<4<5$ let $124,235,345$ be the only cap triples,
    extending the four-point configuration of
    Section~\ref{sec:configurations}. None of these triples ends
    with a pair that begins another, so there is no $4$-cap.
    No height order gives all three triples a drop. Indeed, $235$
    and $345$ would force $h(2)>h(3)>h(4)$, whereas $124$ would
    force $h(2)<h(4)$.

    The edges with cap label $\labtwo$ are $12,23,34$. The
    construction in the proof of Lemma~\ref{lem:height-order}
    gives $4\prec3\prec2\prec1\prec5$. Thus $124$ consists of two
    falls and is admissible for the height labels even though it is
    a cap. To apply Lemma~\ref{lem:label-transfer}, expand $24$ to
    $234$. The resulting path $1234$ has cap labels
    $\labtwo,\labtwo,\labtwo$. Deleting $2$ gives $134$, with cap
    labels $\labone,\labtwo$. We have kept the length and endpoints
    of $124$ and changed its middle vertex. Deleting $3$ instead
    would have left the cap $124$.
  \end{example}
\end{samepage}

\medskip
\noindent\textit{Building the array.}
We choose the last row $M$ first. To make the preceding rows strictly
earlier than $M$ in every column, we solve the problem separately for
each column. We then combine the solutions by sorting corresponding
rows (cf.~Hoffman and Schwartz~\cite{HoffmanSchwartz1978}).

\begin{lemma}
  \label{lem:admissible-array}
  Let $d\ge2$, $k\ge1$, and $|V|\ge\binom{d}{2}+k$. Label the edges
  of $V$ by any function $\lambda$ with values in
  $\{\labone,\labtwo\}$. If there is no admissible $(d+1)$-path,
  there is a $k\times d$ array of vertices of $V$ whose rows are
  laced admissible $d$-paths and whose columns are admissible
  $k$-paths.
\end{lemma}

\begin{proof}
  Apply Lemma~\ref{lem:height-order} to $\lambda$. By
  Lemma~\ref{lem:label-transfer} there is no admissible $(d+1)$-path
  for $\lambda_h$ either. Thus Lemma~\ref{lem:sorting} lets us sort
  any two laced admissible $d$-paths for $\lambda_h$ and obtain two
  such paths.

  We first work with any height order for which there is no admissible
  $(d+1)$-path. We induct on $k$ to construct an array $(v_{i,r})$
  of $k$ laced admissible $d$-paths with strictly increasing columns.
  We check column admissibility at the end. Lemma~\ref{lem:laced-path}
  gives the case $k=1$. Suppose $k\ge2$.

  Choose the last path first. Start with any laced admissible $d$-path
  and sort it successively with every other such path, each time
  keeping the later entry in every column. The resulting path
  $M=(M_1,\ldots,M_d)$ simultaneously attains the latest possible
  vertex in each position.

  Fix a column $r$. We want all $k-1$ entries above $M_r$ in this
  column to be strictly earlier than $M_r$. Delete $M_r$ from $V$,
  leaving at least $\binom{d}{2}+k-1$ points. Restricting both orders
  preserves every remaining height label, so there is still no
  admissible $(d+1)$-path. By induction we obtain an array of $k-1$
  laced admissible $d$-paths with strictly increasing columns. The
  paths and their wings remain admissible in $V$. Every entry in
  column $r$ is at most $M_r$ by the choice of $M$, and none can
  equal the deleted vertex.

  Do this separately for each $r$, starting each time with all of $V$.
  We now have $d$ arrays. For $1\le i<k$, sort the $i$-th rows of
  these arrays successively, this time keeping the \emph{earliest}
  entry in each column. Lemma~\ref{lem:sorting} again gives a laced
  admissible $d$-path.

  To see that each column still increases strictly, take two
  consecutive entries $u,v$ in that column of the new array. In one
  of the $d$ arrays, $v$ occupied the same position. The entry $w$
  immediately preceding it in that column satisfies $u\le w<v$.

  Finally, for each $r$, the last entry in column $r$ is at most the
  corresponding entry in the array obtained by deleting $M_r$, hence
  strictly earlier than $M_r$. We can therefore append $M$ as the
  $k$-th row.

  We have constructed the array for the height labels $\lambda_h$.
  We must now recover admissible paths for $\lambda$ without
  disturbing the order in any column. This is where we use the full
  length of the rows. By Lemma~\ref{lem:label-transfer}, $\lambda$
  and $\lambda_h$ agree on every edge of each $d$-path we have chosen.
  The lemma supplies wings for $\lambda$ as well, though their
  interior vertices may change.

  A column can be shorter, so we check it directly. Fix either
  $\lambda$ or $\lambda_h$. Joining any two rows $i<j$ along the
  edge $v_{i,r}v_{j,r}$ in column $r$ gives a $(d+1)$-path,
  necessarily inadmissible. Hence~\eqref{eq:joining-edge} applies.
  A drop in the column at $v$ would place $v$ strictly before its
  row's turn by the incoming $\labtwo$-edge and strictly after it by
  the outgoing $\labone$-edge. Thus the columns are admissible in
  both labelings.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:interleaved-cups} for configurations]
  Let $P$ be a configuration on $V$ with $1\le k\le d$,
  $|V|\ge\binom{d}{2}+k$, no $4$-cap and no $(d+1)$-cup. Under the
  cap labels $\lambda_P$ every cap triple forces a drop
  (Section~\ref{sec:configurations}). Thus every admissible path is
  a cup, and there is no admissible $(d+1)$-path.

  Apply Lemma~\ref{lem:admissible-array} with $\lambda=\lambda_P$.
  In the resulting array $(v_{i,r})$ the rows, their wings and the
  columns are all admissible paths and hence cups. Write
  $p_i=v_{i,1}$ and $q_i=v_{i,d}$. If $q_1<p_k$, the extension rule
  lets us append $p_k$ to the first row or prepend $q_1$ to the last.
  Either gives a $(d+1)$-cup. Thus $p_k\le q_1$. Since the first and
  last columns increase strictly, the rows interleave.

  Finally, for column $r$ take the prefix of row $1$ ending at
  $v_{1,r}$ and the suffix of row $k$ starting at $v_{k,r}$. Their
  lengths sum to $r+(d-r+1)=d+1$. For $2\le k\le d$ we can shorten
  them at their free ends to total length $k$ while keeping both
  nonempty. This gives the required wings.

  For a planar set $S$ as in Theorem~\ref{thm:interleaved-cups},
  apply the construction to $P_S$. Every cup in $P_S$ has increasing
  successive slopes in $S$, giving the required array.
\end{proof}

\begin{example}[Sorting planar cups]
  \label{ex:sorting-planar-cups}
  Figure~\ref{fig:sorting-planar-cups} shows three laced $4$-cups
  $X,Y,M$ on eight points. No two give the desired array. The rows
  $X,Y$ end at the same point, $X$ agrees with $M$ in columns $2$
  and $3$, and $Y$ agrees with $M$ in column $1$. Yet sorting $X,Y$
  gives a row $U$ strictly earlier than $M$ in every column.

  \begin{figure}[htbp]
    \centering
    \begin{tikzpicture}[
      x=18pt,
      y=-15pt,
      font=\small,
      inner sep=1pt
    ]
      \foreach \step in {0,1,2} {
        \begin{scope}[xshift=\step*164pt]
          \ifnum\step=0
            \foreach \j/\i in {
              1/2,1/3,2/1,2/3,3/1,3/3,4/1,4/2
            } {
              \fill[slate!17,rounded corners=1.5pt]
                (\j-.34,\i-.39) rectangle (\j+.34,\i+.39);
            }
          \fi

          \ifnum\step=2
            \draw[slate!60,line width=.5pt]
              (.36,1.05) -- (.36,2.95);

            \node[cranberry] at (-.29,1.5) {$U$};
            \node[slate] at (-.29,2.5) {$M$};

            \foreach \j/\u/\m in {1/2/3,2/4/5,3/5/6,4/7/8} {
              \node at (\j,1.5) {$\u$};
              \node at (\j,2.5) {$\m$};
            }
          \else
            \draw[slate!60,line width=.5pt]
              (.36,.55) -- (.36,3.45);

            \foreach \j in {2,3} {
              \draw[slate,line width=.6pt,rounded corners=2pt]
                (\j-.404,.53) rectangle (\j+.404,2.47);
            }

            \node[slate] at (-.29,3) {$M$};

            \ifnum\step=0
              \node[cranberry] at (-.29,1) {$X$};
              \node[evergreen] at (-.29,2) {$Y$};

              \foreach \j/\a/\b/\m in {1/2/3/3,2/5/4/5,3/6/5/6,4/7/7/8} {
                \node at (\j,1) {$\a$};
                \node at (\j,2) {$\b$};
                \node at (\j,3) {$\m$};
              }

              \draw[->,slate,line width=.65pt]
                (4.76,2.15) -- (8.08,2.15)
                node[midway,above=3pt,font=\footnotesize] {Sort $X,Y$};
            \else
              \node[cranberry] at (-.29,1) {$U$};
              \node[evergreen] at (-.29,2) {$W$};

              \foreach \j/\u/\v/\m in {1/2/3/3,2/4/5/5,3/5/6/6,4/7/7/8} {
                \node at (\j,1) {$\u$};
                \node at (\j,2) {$\v$};
                \node at (\j,3) {$\m$};
              }

              \draw[->,slate,line width=.65pt]
                (4.76,2.15) -- (8.08,2.15)
                node[midway,above=3pt,font=\footnotesize] {Keep $U,M$};
            \fi
          \fi
        \end{scope}
      }
    \end{tikzpicture}

    \par\medskip

    \begin{tikzpicture}[
      x=27pt,
      y=6.5pt,
      font=\small,
      inner sep=1.5pt,
      line cap=round,
      line join=round
    ]
      \foreach \panel in {0,1} {
        \begin{scope}[xshift=\panel*234pt]
          \foreach \i/\y in {1/5,2/5,3/6,4/-3,5/-4,6/-6,7/-1,8/0} {
            \coordinate (w\i) at (\i,\y);
          }

          \ifnum\panel=0
            \draw[cranberry,line width=1.35pt,densely dashed]
              (w2) -- (w5) -- (w6) -- (w7);
            \draw[white,line width=3.5pt]
              (w3) -- (w4);
            \draw[evergreen,line width=1.4pt]
              (w3) -- (w4) -- (w5) -- (w7);

            \node[cranberry] at (2.43,1.08) {$X$};
            \node[evergreen] at (6.15,.08) {$Y$};
          \else
            \draw[cranberry,line width=1.35pt,densely dashed]
              (w2) -- (w4) -- (w5) -- (w7);
            \draw[evergreen,line width=1.4pt]
              (w3) -- (w5) -- (w6) -- (w7);

            \node[cranberry] at (2.49,.42) {$U$};
            \node[evergreen] at (4.63,1.15) {$W$};
          \fi

          \begin{scope}[
            slate,
            line width=1.25pt,
            dash pattern=on .27pt off 2.85pt
          ]
            \ifnum\panel=0
              \draw (w3) -- (w5);
            \else
              \draw (w3)
                -- ([xshift=2pt,yshift=-3.85pt]w3)
                -- ([xshift=-5pt,yshift=-0.1pt]w5)
                -- (w5);
            \fi

            \draw (w5)
              -- ([xshift=3pt,yshift=-3.6pt]w5)
              -- ([xshift=-4pt,yshift=-1.15pt]w6)
              -- (w6);
            \draw (w6) -- (w8);
          \end{scope}

          \node[slate] at (7.65,-3.58) {$M$};

          \foreach \i/\pos in {1/above,2/above,3/above,4/below,
															 6/below,7/above,8/above} {
            \fill (w\i) circle[radius=1.8pt]
              node[\pos=2.35pt] {$\i$};
          }

          \fill (w5) circle[radius=1.8pt]
            node[above=4pt,xshift=4.6pt] {$5$};
        \end{scope}
      }
    \end{tikzpicture}
    \caption{\textit{Sorting two rows on a fixed set of points.}
      Shading marks ties in a column. Sorting $X,Y$ exchanges the
      boxed entries. The dotted cup $M$ stays fixed. The wings are
      $12,78$ for $X,U$ and $13,78$ for $Y,W$. For $M$ take $123$
      and $8$. The points are $(i,y_i)$ with
      $(y_1,\ldots,y_8)=(5,5,6,-3,-4,-6,-1,0)$.}
    \label{fig:sorting-planar-cups}
  \end{figure}

  Let $P$ be the configuration of the eight points shown. Only one
  edge changes label when we pass to heights, and this change excludes
  a pair for which sorting fails. Comparing slopes gives the cap
  triples
  \[
    abc\quad(1\le a<b\le3<c\le8),\qquad
    456,\quad 578,\quad 678.
  \]
  None of these triples ends with a pair that begins another, so
  there is no $4$-cap. A cup reaching $4$ or beyond uses at most one
  of $1,2,3$, since the last two such points would form a cap with
  the next point. Any four of $4,5,6,7,8$ contain $456$, $578$, or
  $678$ as a consecutive triple. Hence there is no $5$-cup.

  The $\labtwo$-edges are $12,13,23,45,57,67$. Thus $X=2567$ and
  $Z=3478$ are admissible for the cap labels, with admissible wings
  $12,78$ and $123,8$, respectively. Taking the later entry in each
  column gives $3578$. The new edge $57$ joins $5$ from $X$ to $7$
  from $Z$, creating the cap $578$.

  Applying the construction in the proof of
  Lemma~\ref{lem:height-order} to the cap labels gives
  \[
    3 \prec 2 \prec 1 \prec 7 \prec 5 \prec 4 \prec 6 \prec 8.
  \]
  The only edge that changes label is $47$. No cap begins with $47$,
  so $\lambda_P(47)=\labone$. But $7\prec4$, so
  $\lambda_h(47)=\labtwo$, a fall realized by the path $457$. Thus
  $Z=3478$ has a valley at $7$ and is no longer admissible. The rows
  $X,Y,M$ and their wings in the figure remain admissible.

  We now apply Lemma~\ref{lem:admissible-array} with $d=4$ and $k=2$.
  For the height labels, $M=3568$ is latest in every column. The
  third entry of $Z$ is later than that of $M$, but the valley
  excludes $Z$. In fact, if an admissible $4$-path had third entry
  $7$, it would end in the rise $78$, so all four heights would
  have to rise. But the only vertices lower than $7$ are $1,2,3$,
  whose heights decrease in that order. Thus the third entry is at
  most $6$ and the second at most $5$. Starting after $3$ would now
  force $456$, with a valley at $5$. This proves the claim, since
  $M$ ends at $8$.

  Each line below gives a row and wings avoiding one point of $M$.
  The underlined entry precedes that point in the corresponding
  column.
  \[
    \begin{array}{c|cccc|cc}
      \text{Deleted point}
        & \multicolumn{4}{c|}{\text{Row}}
        & \text{Left wing}
        & \text{Right wing} \\
      \hline
      3 & \underline{2} & 5             & 6             & 7
        & 12  & 78 \\
      5 & 2             & \underline{4} & 6             & 7
        & 12  & 78 \\
      6 & 3             & 4             & \underline{5} & 7
        & 123 & 7  \\
      8 & 3             & 4             & 5             & \underline{7}
        & 123 & 7
    \end{array}
  \]
  Taking the earliest entry in each column gives $U=2457$. In fact,
  $X=2567$ and $Y=3457$ alone suffice for this step. Pairing $U$
  with $M$ gives the array in Figure~\ref{fig:sorting-planar-cups}.
\end{example}

\section{Counting polygons}
\label{sec:counting-polygons}

Let $P$ be a configuration on $V$ with no $4$-cap and
$|V|\ge\binom{d}{2}+k$, where $d\ge2$ and $k\ge1$. We use the cap
labels $\lambda_P$ of Section~\ref{sec:configurations}. Recall that
a $\labone$-edge lets us extend a cup to the left and a
$\labtwo$-edge lets us extend one to the right.

\medskip
\noindent\textit{Theorem~\ref{thm:polygon-count} when there is no
$(d+1)$-cup.}
Under the hypothesis that $P$ has no $(d+1)$-cup, the part of
Theorem~\ref{thm:interleaved-cups} conjectured by Baek already
guarantees at least $\binom{k}{2}$ weak $(d+1)$-gons. We have $k\le d$,
since otherwise Lemma~\ref{lem:laced-path} would give an admissible
$(d+1)$-path and hence a $(d+1)$-cup.

We induct on $k$, the case $k=1$ being immediate. The configuration
version of Theorem~\ref{thm:interleaved-cups} gives $k$ interleaved
laced $d$-cups $C_1,\ldots,C_k$ with endpoints as
in~\eqref{eq:interleaving}.

If $p_k<q_1$, then $p_i<p_j<q_i<q_j$ for every $i<j$. The edge
$p_i p_j$ has label $\labtwo$, or we could prepend $p_i$ to $C_j$.
Likewise $q_i q_j$ has label $\labone$, or we could append $q_j$ to
$C_i$. Thus the labels along $p_i p_j q_i q_j$ drop at $p_j$ or $q_i$.
By Observation~\ref{obs:wing-insertion} we obtain $(C_i,p_j)$ or
$(C_j,q_i)$, respectively, since inserting the point between the
wings would give a $(d+1)$-cup. The apex is an endpoint of just one
of our $k$ cups, so the polygon identifies the pair. This gives
$\binom{k}{2}$ distinct weak polygons.

If $p_k=q_1=z$, an apex at $z$ no longer tells us whether we used
$C_1$ or $C_k$ (Section~\ref{subsec:shared-apex}). Instead, delete
$z$ and apply Theorem~\ref{thm:interleaved-cups} again to find $k-1$
interleaved laced $d$-cups in $P[V\setminus\{z\}]$.

The point $z$ is an apex for every one of these new cups. Indeed,
every edge into $z$ has label $\labtwo$, since a $\labone$-edge
would extend $C_k$. Every edge out of $z$ has label $\labone$, since
a $\labtwo$-edge would extend $C_1$. Each new cup must therefore
straddle $z$, or we could append or prepend $z$.
Observation~\ref{obs:wing-insertion} now makes $z$ an apex. This
gives $k-1$ distinct polygons through $z$. Induction gives at least
$\binom{k-1}{2}$ more avoiding $z$.

\medskip
\noindent\textit{The general case of Theorem~\ref{thm:polygon-count}.}
It remains to prove the same bound when $(d+1)$-cups are allowed.
A shared endpoint $z$ may then fail to be an apex. It still suffices
to find $k-1$ polygons through $z$. With distinct endpoints, an
extension or insertion that we ruled out above can itself supply the
polygon for a pair. To recover the pair we choose cups and wings
admissible for the cap labels, as in Section~\ref{sec:configurations}.

When $(d+1)$-cups are allowed, we can no longer invoke
Theorem~\ref{thm:interleaved-cups} to obtain an array of interleaved
laced $d$-cups. But to form a polygon from a pair of rows, we used
only their endpoints and wings. We can therefore dispense with the
ordering of the interior columns and instead seek $k$ laced admissible
$d$-paths with distinct starts and distinct ends. Equivalently, we
seek a matching of $k$ starts to $k$ ends by such paths.

If the matched ends are out of order, we return to the sorting
argument from the proof of Theorem~\ref{thm:interleaved-cups}.
Sorting two such paths with the height labels either exchanges their
ends or yields a $(d+1)$-path from the start of one to the end of the
other (Lemma~\ref{lem:sorting}). We choose a matching in which no
such exchange is possible. Transferring the resulting longer path to
the cap labels gives a $(d+1)$-cup with the same endpoints
(Lemma~\ref{lem:label-transfer}), a polygon for that pair.

\begin{lemma}
  \label{lem:endpoint-matching}
  Let $d\ge2$, $k\ge1$, and $|V|\ge\binom{d}{2}+k$. For every labeling
  $\lambda$ of the edges of $V$ by $\labone$ and $\labtwo$, we can
  choose $k$ laced admissible $d$-paths with starts
  $p_1<\cdots<p_k$ and distinct ends $q_1,\ldots,q_k$ such that for
  each $i<j$ with $q_i>q_j$, an admissible $(d+1)$-path runs from
  $p_i$ to $q_j$ or from $p_j$ to $q_i$.
\end{lemma}

\begin{proof}
  Apply Lemma~\ref{lem:height-order} to $\lambda$. We choose the
  matching using the height labels $\lambda_h$ and return to
  $\lambda$ only after fixing the endpoints. Form a bipartite graph
  with a left and a right copy of $V$. Join $p$ on the left to $q$
  on the right if a laced admissible $d$-path for $\lambda_h$ runs
  from $p$ to $q$.

  Take any vertex cover. Identifying the two copies of each vertex
  gives a subset of $V$ meeting every laced admissible $d$-path at
  an endpoint. By Corollary~\ref{cor:vertex-deletion} this subset,
  and hence the cover, has size at least $k$. By K\H onig's theorem
  the maximum matching size equals the minimum cover size, so we
  can match $k$ pairs.

  Fix the $k$ matched vertices on each side. The two copies of a
  point may both be matched, so a start may equal an end. Order the
  starts $p_1<\cdots<p_k$. Among matchings of these vertices choose
  one with lexicographically least list of ends $(q_1,\ldots,q_k)$.
  Take a laced admissible $d$-path from each $p_i$ to $q_i$.

  An \emph{inversion} $i<j$ with $q_i>q_j$ gives nested intervals
  $p_i<p_j<q_j<q_i$. If sorting the two rows gave laced admissible
  $d$-paths, we could exchange $q_i$ and $q_j$, decreasing the list
  at its first changed entry, $i$. Thus Lemma~\ref{lem:sorting}
  gives the required $(d+1)$-path.

  By Lemma~\ref{lem:label-transfer} each matched pair is joined by
  a laced admissible $d$-path for $\lambda$. The longer paths
  witnessing inversions also transfer to $\lambda$ with their
  endpoints unchanged.
\end{proof}

\medskip
\noindent\textit{A shared endpoint.}
Following Baek~\cite[Definition~5.1]{Baek2025}, call $z$ a
\emph{$(d,d)$-join} if a $d$-cup $C$ ends at $z$ and a $d$-cup $D$
starts there. Balko and Valtr~\cite{BalkoValtr2017} used a join to
obtain one polygon in the absence of $(d+1)$-cups
(see also~\cite[Lemma~5.3]{Baek2025}).

In the special case every edge into $z$ had label $\labtwo$ and
every edge out had label $\labone$. Now each exception gives a
polygon through $z$ by extending $C$ or $D$. For $d\ge3$ these
polygons are distinct. By marking the other endpoint of each
exceptional edge on its corresponding polygon, we can eliminate all
the exceptions at a cost of at most one vertex per polygon.

We also mark one vertex other than $z$ on each remaining polygon
through $z$. If there were too few polygons,
Corollary~\ref{cor:vertex-deletion} would still give a laced cup
after we deleted all the marked vertices and $z$. This cup would
give a polygon through $z$ that we had missed.

As we delete vertices, we keep the cap labels of $P$. For example,
$xy$ retains label $\labtwo$ even if we delete every $w$ for which
$xyw$ is a cap. Every remaining cap still has a
drop~\cite[Lemma~3.3]{Baek2025}, so the extension rule and
Observation~\ref{obs:wing-insertion} still apply.

\begin{lemma}
  \label{lem:polygons-through-join}
  Let $d\ge3$ and $k\ge1$. Let $P$ be a configuration on $V$ with
  $|V|\ge\binom{d}{2}+k$ and no $4$-cap. If $z$ is a $(d,d)$-join,
  at least $k-1$ distinct weak $(d+1)$-gons contain $z$.
\end{lemma}

\begin{proof}
  Fix $d$-cups $C$ ending at $z$ and $D$ starting at $z$. On each
  weak $(d+1)$-gon through $z$ we mark one point other than $z$.
  Our first marks eliminate all $\labone$-edges into $z$ and
  $\labtwo$-edges out of $z$.

  For each $u<z$ with $uz$ labeled $\labone$, mark $u$ on $uD$.
  For each $v>z$ with $zv$ labeled $\labtwo$, mark $v$ on $Cv$.
  The cups $uD$ have distinct first vertices and the cups $Cv$ have
  distinct last vertices. No cup belongs to both families, since
  $z$ is second in $uD$ and $d$-th in $Cv$, with $d\ge3$. On each
  remaining polygon through $z$ mark any vertex other than $z$.

  Let $T$ be the set of marks and put $V'=V\setminus(T\cup\{z\})$.
  Only $\labtwo$-edges lead from $V'$ into $z$ and only
  $\labone$-edges from $z$ into $V'$. If $|T|<k-1$, we have deleted
  fewer than $k$ points, including $z$.
  Corollary~\ref{cor:vertex-deletion} gives a laced admissible
  $d$-path in $V'$ with both wings there. If this cup lies to the
  left of $z$, append $z$ along a $\labtwo$-edge. If it lies to the
  right, prepend $z$ along a $\labone$-edge. If it straddles $z$,
  apply Observation~\ref{obs:wing-insertion}. In every case we
  obtain a polygon through $z$ using only vertices of $V'\cup\{z\}$.
  It avoids every mark, a contradiction.

  Thus $|T|\ge k-1$. Since we marked one vertex per polygon and
  different polygons may have received the same mark, at least
  $|T|$ weak $(d+1)$-gons contain $z$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:polygon-count} for configurations]
  Let $P$ be a configuration on $V$ with $|V|\ge\binom{d}{2}+k$ and
  no $4$-cap. For $d=2$ every triple gives a weak triangle. A $3$-cup
  already is one, and the middle point of a $3$-cap is an apex for
  its endpoints. Thus there are at least
  $\binom{k+1}{3}\ge\binom{k}{2}$ weak triangles. For $d\ge3$ we
  induct on $k$, the case $k=1$ being immediate.

  If $P$ has a $(d,d)$-join $z$, we count as in the special case.
  Lemma~\ref{lem:polygons-through-join} gives at least $k-1$ weak
  polygons through $z$, and induction on $P[V\setminus\{z\}]$ gives
  at least $\binom{k-1}{2}$ more avoiding $z$, for a total of at
  least $\binom{k}{2}$.

  Suppose now that there is no join. Apply
  Lemma~\ref{lem:endpoint-matching} with $\lambda=\lambda_P$. We
  obtain $k$ laced admissible $d$-paths $C_i$ with starts
  $p_1<\cdots<p_k$, distinct ends $q_i$, and admissible wings $A_i,B_i$.
  These paths and wings are cups. No start is an end, since that
  would give a join. Thus each of the $2k$ endpoints identifies a
  unique matched cup.

  \smallskip
  \noindent\emph{Choosing a polygon for each pair.}
  Fix $i<j$. If possible, take an admissible $(d+1)$-cup with one
  endpoint in $\{p_i,q_i\}$ and the other in $\{p_j,q_j\}$. This
  covers all inversions by Lemma~\ref{lem:endpoint-matching}.

  This choice is also possible when $q_i<p_j$. If $q_ip_j$ has
  label $\labone$, prepend $q_i$ to $C_j$ to get endpoints $q_i,q_j$.
  If it has label $\labtwo$, append $p_j$ to $C_i$ to get endpoints
  $p_i,p_j$.

  If no such admissible cup exists, then $p_i<p_j<q_i<q_j$. We
  recover the same labels as in the special case. Indeed, a
  $\labone$-edge $p_i p_j$ would make $p_i C_j$ admissible, and a
  $\labtwo$-edge $q_i q_j$ would make $C_i q_j$ admissible. Either
  extension would have the required endpoints. Thus the first and
  last edges along $p_i p_j q_i q_j$ have labels $\labtwo$ and
  $\labone$, respectively, so the labels again drop exactly once.

  If the labels drop at $x=p_j$, take $C=C_i$. If they drop at
  $x=q_i$, take $C=C_j$. With $A,B$ the wings of $C$, both outcomes
  of Observation~\ref{obs:wing-insertion} are now possible. We take
  $(C,x)$ if $x$ is an apex and $AxB$ otherwise
  (Figure~\ref{fig:endpoint-insertion}).

  \begin{figure}[htbp]
    \centering
    \begin{tikzpicture}[
      x=34pt,
      y=1pt,
      font=\small,
      inner sep=1pt,
      line cap=round
    ]
      \foreach \panel in {0,1} {
        \begin{scope}[xshift=\panel*207pt]
          \draw[evergreen,line width=1.15pt]
            (1,0) .. controls (1.3,42) and (2.7,42) .. (3,0);
          \draw[white,line width=3.6pt]
            (2,0) .. controls (2.3,42) and (3.7,42) .. (4,0);
          \draw[cranberry,line width=1.15pt,densely dashed]
            (2,0) .. controls (2.3,42) and (3.7,42) .. (4,0);

          \node[evergreen] at (1.88,39) {$C_i$};
          \node[cranberry] at (3.12,39) {$C_j$};

          \ifnum\panel=0
            \draw[slate,line width=1pt]
              (.22,-18) .. controls (.7,-22) and (.93,-15) .. (1,0);
            \draw[slate,line width=1pt]
              (3,0) .. controls (3.15,-18) and (3.55,-23) .. (3.92,-20);
            \draw[slate,line width=1pt]
              (1,0) .. controls (1.18,-19) and (1.82,-19) .. (2,0);

            \node at (.44,-29) {$A_i$};
            \node at (3.75,-31) {$B_i$};
            \node at (1.5,-23) {$\labtwo$};
            \node[fill=white] at (2.5,-23) {$\labone$};
          \else
            \draw[slate,line width=1pt]
              (1.08,-20) .. controls (1.45,-23) and (1.85,-18) .. (2,0);
            \draw[slate,line width=1pt]
              (4,0) .. controls (4.07,-15) and (4.3,-22) .. (4.78,-18);
            \draw[slate,line width=1pt]
              (3,0) .. controls (3.18,-19) and (3.82,-19) .. (4,0);

            \node at (1.25,-31) {$A_j$};
            \node at (4.56,-29) {$B_j$};
            \node[fill=white] at (2.5,-23) {$\labtwo$};
            \node at (3.5,-23) {$\labone$};
          \fi

          \draw[slate,line width=1pt]
            (2,0) .. controls (2.18,-19) and (2.82,-19) .. (3,0);

          \ifnum\panel=0
            \draw[black,line width=.85pt] (2,0) circle[radius=4.3pt];
          \else
            \draw[black,line width=.85pt] (3,0) circle[radius=4.3pt];
          \fi

          \foreach \i/\u in {1/p_i,2/p_j,3/q_i,4/q_j} {
            \fill (\i,0) circle[radius=1.7pt];

            \ifnum\i<3
              \node[left=5pt] at (\i,0) {$\u$};
            \else
              \node[right=5pt] at (\i,0) {$\u$};
            \fi
          }
        \end{scope}
      }
    \end{tikzpicture}
    \caption{\textit{Inserting an endpoint between the wings.}
      In each schematic the upper arcs pair the endpoints of $C_i$
      and $C_j$. The lower arcs trace $A_i p_j B_i$ (left) and
      $A_j q_i B_j$ (right). The labels drop from $\labtwo$ to
      $\labone$ at the circled point.}
    \label{fig:endpoint-insertion}
  \end{figure}

  \smallskip
  \noindent\emph{Recovering the pair.}
  If we obtain $(C,x)$, then $C$ identifies one matched cup and the
  endpoint $x$ identifies the other, even if $x\in C$.

  For a $(d+1)$-cup, read its cap labels in $P$. If there is no
  drop, its endpoints identify the two matched cups. Otherwise it
  arose as $AxB$. By Observation~\ref{obs:wing-insertion} its unique
  drop identifies $x$, an endpoint of one matched cup. The neighbors
  $p,q$ of $x$ in $AxB$ are the endpoints of the other cup $C$. Thus
  different pairs give different weak polygons, proving the bound
  in $P$.

  Finally, let $S$ be as in Theorem~\ref{thm:polygon-count} and apply
  the bound to $P_S$. Each weak polygon gives a convex polygon in
  $S$. Since its vertices determine both hulls uniquely, we obtain
  at least $\binom{k}{2}$ distinct convex $(d+1)$-gons in $S$.
\end{proof}

\section{Remarks and sharpness}
\label{sec:remarks-sharpness}

\subsection{Order of intersections}
\label{subsec:intersection-order}

In Figure~\ref{fig:path-turns} the rows meet at $8$, after the first
row's turn and before the second's. To explain this pattern we return
to the height labels of Lemma~\ref{lem:admissible-array}. Every row
and column of the array is admissible for these labels, and there is
no admissible $(d+1)$-path.

Take rows $i<j$ and columns $r<s$. In the resulting $2\times2$ array
the minimum height occurs off the main diagonal. This gives the
\emph{rectangle inequality}
\begin{equation}
  \label{eq:rectangle-inequality}
  \begin{array}{c|cc}
      & r & s \\
    \hline
    i & u & y \\
    j & x & w
  \end{array}
  \qquad\qquad
  \min\nolimits_{\prec}\{x,y\}
    \prec \min\nolimits_{\prec}\{u,w\}.
\end{equation}
Indeed, joining the rows in either column gives an inadmissible
$(d+1)$-path, so~\eqref{eq:joining-edge} applies. If $u\prec x$,
then $ux$ rises. Hence $u$ follows the turn of row $i$, so $y\prec u$.
Likewise, if $w\prec y$, then $yw$ falls, so $w$ precedes the turn of
row $j$ and $x\prec w$. Thus each diagonal entry has a lower
off-diagonal entry.

\begin{corollary}
  \label{cor:intersection-order}
  In the array constructed in the proof of
  Theorem~\ref{thm:interleaved-cups}, no vertex occurs more than
  twice. In each row, read the repeated vertices in increasing order
  of column index. The indices of the other rows containing them
  increase strictly. The same holds with rows and columns interchanged.
\end{corollary}

\begin{proof}
  The pattern in Figure~\ref{fig:path-turns} is necessary. If
  $v=v_{i,r}=v_{j,s}$ with $i<j$, then $s<r$ since rows and columns
  are increasing. In the rectangle on rows $i,j$ and columns $s,r$,
  $v$ occupies both off-diagonal positions.
  Thus~\eqref{eq:rectangle-inequality} gives $v\prec v_{i,s}$ and
  $v\prec v_{j,r}$. In row $i$ a higher point precedes $v$, so $v$
  follows the turn. In row $j$ a higher point follows $v$, so $v$
  precedes the turn.

  If $v$ occurred in rows $i<j<\ell$, it would both precede and
  follow the turn in row $j$. Nor can two rows share two vertices,
  since their heights would decrease in one row and increase in
  the other.

  Let $x<y$ in row $i$ occur again as $x=v_{j,s}$ and $y=v_{\ell,t}$.
  We know $j\ne\ell$. Suppose $j>\ell$. Then $s<t$, since for $s\ge t$
  the increase along rows and columns would give
  $x=v_{j,s}\ge v_{j,t}>v_{\ell,t}=y$. Consider the rectangle
  \[
    \begin{array}{c|cc}
          & s & t \\
      \hline
      \ell & u & y \\
      j    & x & w
    \end{array}.
  \]
  If $x\prec y$, then $x\prec w$ by~\eqref{eq:rectangle-inequality}.
  Thus $x$ precedes a higher point in both rows ($y$ in row $i$ and
  $w$ in row $j$), so it precedes both turns. If $y\prec x$, then
  $y\prec u$ by~\eqref{eq:rectangle-inequality}. Now $y$ follows a
  higher point in both rows ($x$ in row $i$ and $u$ in row $\ell$),
  so it follows both turns. Either conclusion contradicts what we
  proved above. A repeated vertex must follow the turn in the earlier
  row and precede it in the later row. Thus $j<\ell$.

  Transposing the array preserves strict increase in the point order,
  the rise and fall of the heights, and the rectangle
  inequality~\eqref{eq:rectangle-inequality}. The same proof therefore
  applies to columns.
\end{proof}

We can also bound the positions of a shared vertex. If
$v=v_{i,r}=v_{j,s}$ with $i<j$, then
\begin{equation}
  \label{eq:shared-vertex-positions}
  i \le s \le i+d-k,\qquad j \le r \le j+d-k.
\end{equation}
The vertex $v$ precedes the turns in row $j$ and column $r$ by the
proof above and its transpose. The rising prefixes through $v$ have
$s$ and $i$ vertices, respectively. Either prefix can be followed by
the remainder of either path, since both prefixes rise all the way
to $v$.

Following the column through $v$ and then the row gives $i+(d-s)$
vertices, and the reverse choice gives $s+(k-i)$. Both lengths are
at most $d$, giving the bounds on $s$. Similarly, $v$ follows the
turns in row $i$ and column $s$. Exchanging their falling suffixes
gives $r+(k-j)\le d$ and $j+(d-r)\le d$, proving the bounds on $r$.

Suppose the configuration $P$ on $V$ has $|V|=\binom{d}{2}+k$. Let
$a$ count the points outside the array and $b$ the pairs of disjoint
rows. Each intersecting pair accounts for one point occurring twice,
so
\[
  |V|-a = kd-\left(\binom{k}{2}-b\right),
  \qquad\text{whence}\qquad
  a+b = \binom{d-k}{2}.
\]
Thus for $k=d-1$ or $k=d$ the rows cover every point and meet
pairwise. For $k=d$, \eqref{eq:shared-vertex-positions} gives $s=i$
and $r=j$, so $v_{i,j}=v_{j,i}$ for every $i<j$. Thus the array is
symmetric and $p_d=v_{d,1}=v_{1,d}=q_1$.

\subsection{Sharpness for interleaved cups and convex polygons}
\label{subsec:sharpness}

Following Erd\H os and Szekeres~\cite[\S2]{ErdosSzekeres1960}, form a
planar set $S$ by placing blocks of sizes $1,\ldots,d$ successively
from left to right, with each block a cup. Put each new block high
enough above all preceding blocks that every slope from an old point
to a new one exceeds every slope within either part.

A cup meeting both parts uses just one new point, since a second
would give a slope decrease. A cap meeting both uses just one old
point, since two would give a slope increase at the crossing. It
uses at most two new points since the new block is a cup. Thus there
is no $4$-cap.

A cup starting in block $j$ uses at most $j$ points there and at most
one per later block, hence at most $j+(d-j)=d$ in all. Equality
requires starting at the first point of block $j$ and ending in the
last block. Deleting $d-k$ of these possible starts leaves
$\binom{d}{2}+k$ points and creates no new $d$-cups. Thus at most
$k$ possible starts remain. Since interleaved cups have distinct
starts, the number $k$ of interleaved cups guaranteed by
Theorem~\ref{thm:interleaved-cups} is sharp.

In the full planar set $S$, $d$ interleaved $d$-cups use all possible
starts and ends. The first point of the last block is then both
$p_d$ and $q_1$, so equality in~\eqref{eq:interleaving} must be allowed.

\begin{example}[The heights in Figure~\ref{fig:path-turns}]
  \label{ex:block-heights}
  Take $d=5$ and number the fifteen points of $S$ from left to right.
  By the slope comparison above, an increasing triple $xyz$ is a cap
  exactly when $y,z$ lie in the same block and $x$ lies in an earlier
  block (cf.~\cite{MoshkovitzShapira2014} and~\cite[\S\S3--4]{Baek2025}).
  Thus $xy$ has cap label $\labtwo$ exactly when $y$ lies in a later
  block than $x$ and has a successor in that block.

  To build the height order, keep the points of each block in
  increasing order. Place the last point of each new block above all
  earlier blocks and its other points below them. In the fourth block,
  $7,8,9$ go below $1,\ldots,6$ and $10$ goes above them. An edge
  falls precisely when it enters a new block before that block's last
  point. Thus the height labels agree with the cap labels on every
  edge. The ranks in this order give the heights in
  Figure~\ref{fig:path-turns}. For instance, only $7$ and the first
  four points of the last block, $11,12,13,14$, lie below $8$, so
  $h(8)=6$.

  \medskip
  \noindent
  \begin{minipage}{.685\linewidth}
    The two paths in the figure are rows $2$ and $4$ of the symmetric
    array at right. Row $i$ lists all of block $i$, then the $i$-th
    point of each later block. It rises through column $i$ and falls
    thereafter. Thus $8$ follows the turn in row $2$ and precedes
    the turn in row $4$. The rows interleave, with $p_5=q_1=11$.
  \end{minipage}\hfill
  \begin{minipage}{.30\linewidth}
    \centering
    $\begin{array}{ccccc}
      1 & 2 & 4 & 7 & 11 \\
      \color{evergreen}2
        & \color{evergreen}3
        & \color{evergreen}5
        & \color{evergreen}8
        & \color{evergreen}12 \\
      4 & 5 & 6 & 9 & 13 \\
      \color{cranberry}7
        & \color{cranberry}8
        & \color{cranberry}9
        & \color{cranberry}10
        & \color{cranberry}14 \\
      11 & 12 & 13 & 14 & 15
    \end{array}$
  \end{minipage}

  \smallskip
  For the wings of row $i$, take the prefix of the first column
  through row $i$ and the suffix of the last column starting there.
  Their lengths sum to $6$. Delete the first vertex of the prefix
  if $i>1$, and the last vertex of the suffix if $i=1$. This gives
  wings of total length $5$. By symmetry the columns are laced as
  well.
\end{example}

A small change to the block sizes gives a sharp result for the
polygon count as well. At $k=2$ we can attain equality in
Theorem~\ref{thm:polygon-count}, whereas at $k=3$ the theorem already
guarantees three polygons.

\begin{corollary}
  \label{cor:polygon-thresholds}
  For every $d\ge3$, the least number of planar points in general
  position with no $4$-cap that guarantees two convex $(d+1)$-gons
  is $\binom{d}{2}+3$. The same threshold holds for three such
  polygons. Both thresholds remain unchanged if we also exclude
  $(d+1)$-cups.
\end{corollary}

\begin{proof}
  By Theorem~\ref{thm:polygon-count} it suffices to construct
  $\binom{d}{2}+2$ points with no $4$-cap, no $(d+1)$-cup and just
  one convex $(d+1)$-gon.

  Omit the block of size $d-1$ from the construction above. The
  remaining blocks have sizes $1,\ldots,d-2,d$, for a total of
  $\binom{d-1}{2}+d=\binom{d}{2}+1$ points. The last block $B$ is
  the unique $d$-cup. Indeed, a cup starting in block $j\le d-2$
  has at most $j$ points there and at most one in each of the
  $d-1-j$ later blocks.

  Insert a point $z$ between the first two points of $B$ in the
  horizontal order. Put $z$ above every line through two old points.
  Then every triple with $z$ as an endpoint is a cup, and every
  triple with $z$ in the middle is a cap. In a $4$-cap each point
  is an endpoint of at least one of the two consecutive triples.
  Thus adding $z$ creates no $4$-cap.

  There was no $(d+1)$-cup before we added $z$, since $B$ was the
  only $d$-cup. A new $(d+1)$-cup would have $z$ as an endpoint and
  hence all of $B$ on one side of $z$, which is impossible.

  It remains to count convex $(d+1)$-gons with an apex. If the lower
  hull contained $z$, then $z$ would have to be an endpoint of that
  cup and hence of the upper cap. No cap triple has $z$ as an
  endpoint. The lower hull is therefore $B$. Of the points between
  its endpoints, only $z$ lies above their chord. We obtain exactly
  one polygon, $(B,z)$.
\end{proof}

\subsection{Counting by vertex sets}
\label{subsec:vertex-sets}

The averaging argument in Section~\ref{subsec:averaging} depends on
how many vertices a polygon uses. A subset of a planar set contains
a given convex pentagon precisely when it contains all five vertices.
The weak pentagon $(1234,2)$ of Section~\ref{sec:configurations}
already appears in every subset containing $1,2,3,4$. A simple
condition ensures that each weak $(d+1)$-gon corresponds to a
distinct set of $d+1$ vertices.

Suppose that a configuration has no $4$-cap and that every subsequence
of a cup is a cup. In a weak $(d+1)$-gon $(C,x)$ with endpoints $p,q$,
the cap $pxq$ then implies $x\notin C$. Hence there are $d+1$ distinct
vertices. They also determine the polygon. The first and last give
$p,q$, and $x$ is the unique vertex $v$ between them for which $pvq$
is a cap. The remaining vertices give $C$. In a $(d+1)$-cup there is
no such $v$.

The subsequence property holds for \emph{signotopes of rank
$3$}~\cite{BaekBalko2026}. These are configurations in which the types
of $wxy,wxz,wyz,xyz$ change at most once for each $w<x<y<z$. If $wxy$
and $xyz$ are cups, then so are $wxz$ and $wyz$. Thus deleting a
vertex from a cup leaves a cup, since any new consecutive triple is
one of these two middle triples on four consecutive vertices.

By the configuration version of Theorem~\ref{thm:polygon-count}, a
signotope of rank three with at least $\binom{d}{2}+k$ vertices and
no $4$-cap therefore has at least $\binom{k}{2}$ distinct sets of
$d+1$ vertices supporting weak $(d+1)$-gons.

\subsection{Averaging over subsets}
\label{subsec:averaging}

For fixed $d$, Theorem~\ref{thm:polygon-count} gives a quadratic
lower bound on the number of convex $(d+1)$-gons. Applying it to
subsets of a suitable size shows that a positive fraction of all
sets of $d+1$ points are in convex position.

Fix $d\ge3$ and put $N_0=\binom{d+1}{2}$. Let $S$ be a set of
$N>N_0$ planar points in general position with no $4$-cap. Write
$Q$ for the number of convex $(d+1)$-gons in $S$. For each
$m=\binom{d}{2}+j\le N$ with $j\ge2$, choose an $m$-element subset
of $S$ uniformly at random.

By Theorem~\ref{thm:polygon-count} the subset contains at least
$\binom{j}{2}$ convex $(d+1)$-gons. Each of the $Q$ polygons occurs
with probability $\binom{m}{d+1}/\binom{N}{d+1}$, since we must select
all $d+1$ of its vertices. Taking expectations and rearranging gives
\[
  Q \ge \binom{N}{d+1}\frac{\binom{j}{2}}{\binom{m}{d+1}}.
\]
Increasing $m$ by $1$, for $m<N$, multiplies the bound by
\[
  \frac{(j+1)(m-d)}{(j-1)(m+1)}
    = 1+\frac{(d-1)(d-1-j)}{(j-1)(m+1)}.
\]
The bound therefore increases up to $j=d-1$, takes the same value at
$j=d$, and then decreases. The two optimal subset sizes are $N_0-1$
and $N_0$. Both give a strictly better bound than taking $m=N$, which
recovers Theorem~\ref{thm:polygon-count}.

\begin{corollary}
  \label{cor:polygon-density}
  Let $d\ge3$ and $N>N_0=\binom{d+1}{2}$. The number $Q$ of convex
  $(d+1)$-gons determined by $N$ planar points in general position
  with no $4$-cap satisfies
  \[
    \frac{\binom{d}{2}}{\binom{N_0}{d+1}}\binom{N}{d+1}
      \ \le\ Q\ \le\ \binom{N}{d+1}.
  \]
  In particular, $Q=\Theta_d(N^{d+1})$ for fixed $d$.
\end{corollary}

The same bounds hold for the number of distinct sets of $d+1$ vertices
supporting weak $(d+1)$-gons in a rank-three signotope on $N$ vertices
with no $4$-cap. Indeed, every subset inherits the signotope condition,
so the count in Section~\ref{subsec:vertex-sets} applies to each
subset.

Averaging Baek's result~\cite[Theorem~1.6]{Baek2025} amounts to
taking $j=2$. This already gives the order $N^{d+1}$ and is optimal
among these choices for $d=3$. For $d\ge4$,
Corollary~\ref{cor:polygon-density} gives a strictly larger coefficient
of $\binom{N}{d+1}$.

\subsection{Different pairs can give the same polygon}
\label{subsec:shared-apex}

By Corollary~\ref{cor:polygon-thresholds}, nine points are needed to
guarantee three convex pentagons when there is no $4$-cap. The eight
points in Figures~\ref{fig:lacing-interleaving}
and~\ref{fig:adjoining-apex} have neither a $4$-cap nor a $5$-cup.
They contain three interleaved laced $4$-cups but determine only two
convex pentagons.

The third cup $C_3=4568$ starts where $C_1$ ends. Pairing $C_2$ with
either gives the same pentagon. This is why, in the special case of
Section~\ref{sec:counting-polygons}, we use the size hypothesis to
apply Theorem~\ref{thm:interleaved-cups} again after deleting a shared
endpoint.
\par\nopagebreak
\smallskip
\noindent
\begin{minipage}{.712\linewidth}
  Take $S=\{(i,y_i):1\le i\le8\}$, where
  \[
    (y_1,\ldots,y_8) = (3,-1,2,6,0,0,10,14).
  \]
  Figure~\ref{fig:two-pentagons} uses these coordinates. The shear
  in Figures~\ref{fig:lacing-interleaving} and~\ref{fig:adjoining-apex}
  subtracts $1.45(i-1)$ from $y_i$ and reduces every slope by $1.45$.
  Here $p_3=q_1=4$.
\end{minipage}\hfill
\begin{minipage}{.27\linewidth}
  \centering
  $\begin{array}{c|ccc}
    i & A_i & C_i  & B_i \\
    \hline
    1 & 1   & 1234 & 456 \\
    2 & 13  & 3567 & 78  \\
    3 & 234 & 4568 & 8
  \end{array}$
\end{minipage}

\begin{figure}[htbp]
  \centering
  \begin{tikzpicture}[
    x=18pt,
    y=5.55pt,
    font=\small,
    inner sep=1.4pt,
    line join=round,
    line cap=round
  ]
    \foreach \panel in {0,1,2} {
      \begin{scope}[xshift=\panel*159pt]
        \foreach \i/\v in {
          1/3,2/-1,3/2,4/6,5/0,6/0,7/10,8/14
        } {
          \coordinate (p\i) at (\i,\v);
        }

        \ifnum\panel<2
          \fill[evergreen!10]
            (p3) -- (p5) -- (p6) -- (p7) -- (p4) -- cycle;
          \draw[evergreen,line width=1.35pt]
            (p3) -- (p5) -- (p6) -- (p7);
          \draw[slate,densely dashed,line width=.95pt]
            (p4) -- (p7);

          \node[evergreen] at (3.91,-1.13) {$C_2$};

          \ifnum\panel=0
            \draw[cranberry,line width=1.35pt,densely dashed]
              (p1) -- (p2) -- (p3) -- (p4);

            \node[cranberry] at (2.06,4.4) {$C_1$};
          \else
            \draw[slate,densely dashed,line width=.95pt]
              (p3) -- (p4);
            \draw[cranberry,line width=1.35pt,densely dashed]
              (p4) -- (p5)
              -- ([xshift=2pt,yshift=2.65pt]p5)
              -- ([xshift=-2pt,yshift=2.65pt]p6)
              -- (p6) -- (p8);

            \node[cranberry] at (5.12,4.4) {$C_3$};
          \fi
        \else
          \begin{scope}[overlay]
            \clip (p3) -- (p5) -- (p6) -- (p8) -- (p4) -- cycle;

            \begin{scope}[
              shift={(p5)},
              x=1pt,
              y=1pt,
              rotate=-35,
              line cap=butt
            ]
              \foreach \y in {-35,-17,...,110} {
                \draw[cranberry!68,line width=3.5pt]
                  (-50,\y) -- (60,\y);
                \draw[cranberry!68,line width=1pt]
                  (-50,\y+3.75) -- (60,\y+3.75);
                \draw[evergreen!64,line width=3.5pt]
                  (-50,\y+9.0) -- (60,\y+9.0);
                \draw[evergreen!64,line width=1pt]
                  (-50,\y+12.75) -- (60,\y+12.75);
              }
            \end{scope}

            \fill[white,rounded corners=2.5pt]
              ([xshift=-11pt,yshift=-5pt]p7)
              rectangle ([xshift=3pt,yshift=5pt]p7);

            \draw[white,line width=3pt]
              (p3) -- (p5) -- (p6) -- (p8) -- (p4) -- cycle;
          \end{scope}

          \draw[slate,line width=1.35pt]
            (p3) -- (p5) -- (p6) -- (p8);
          \draw[slate,densely dashed,line width=.95pt]
            (p3) -- (p4) -- (p8);
        \fi

        \foreach \i/\pos in {1/above,2/below,3/above left,
														 4/above left,5/below,6/below,8/above} {
          \fill (p\i) circle[radius=1.7pt]
            node[\pos=1.4pt] {$\i$};
        }

        \ifnum\panel<2
          \fill (p7) circle[radius=1.7pt]
            node[above left=1.5pt] {$7$};
        \else
          \fill (p7) circle[radius=1.7pt]
            node[left=1.5pt] {$7$};
        \fi
      \end{scope}
    }
  \end{tikzpicture}
  \caption{\textit{Three interleaved laced cups and only two pentagons.}
    Pairing $C_2$ with either $C_1$ or $C_3$ gives $(C_2,4)$.
    The right panel shows $(3568,4)$.}
  \label{fig:two-pentagons}
\end{figure}

The starts and ends are both in increasing order, and all three cups
and their displayed wings are admissible for $\lambda_{P_S}$.

The endpoint sequences $1347$ and $3478$ have labels
$\labtwo,\labtwo,\labone$ and $\labtwo,\labone,\labone$, respectively.
Both drops occur at $4$ in the cap $347$. Thus pairing $C_2$ with
either neighbor gives the same polygon $(3567,4)$.

Rows $C_2$ and $C_3$ agree in columns $2$ and $3$. No point occurs
more than twice, but at the repeated points $3,5,6$ of $C_2$ the
other rows have indices $1,3,3$. Thus interleaving alone does not
imply the strict increase in Corollary~\ref{cor:intersection-order}.

To verify the count in Figure~\ref{fig:two-pentagons}, put
$I=\{2,3,4\}$ and $J=\{5,6\}$. Comparing slopes, we find that no
three points are collinear and that the $3$-caps are
\[
  \begin{array}{ll}
    1ab  & (a\in\{3,4\},\ b\in J), \\
    aa'b & (a,a'\in I,\ a<a',\ 5\le b\le8), \\
    256,\ 578,\ 678. &
  \end{array}
\]
No $3$-cap ends with a pair that begins another $3$-cap, so there is
no $4$-cap.

A cup reaching $5$ or beyond uses at most one point of $I$, since
the last two such points would form a cap with the next point. A
$4$-cup avoiding $1$ must therefore meet $J$. It cannot then use
both $7$ and $8$, since $578$ and $678$ are caps. It follows that
the cup has the form $a56b$ with $a\in I$ and $b\in\{7,8\}$. The
cap $256$ leaves just $3567$, $3568$, $4567$, and $4568$.

The last four vertices of a $5$-cup would avoid $1$ and hence form
one of these four cups. But for each such $a56b$, any earlier point
$c<a$ makes $ca5$ a cap.

A $4$-cup starting at $1$ could have an apex only if it ended in $J$,
since every $3$-cap starting at $1$ ends there. Such a cup would be
$1a56$ with $a\in I$, ruled out by $256$, $135$, and $145$.

For the four cups avoiding $1$, the only possible upper hulls with
an apex are $347$ and $348$. These give precisely the two pentagons
in Figure~\ref{fig:two-pentagons}.

\section*{Acknowledgments}

This work was conducted while I was visiting the Technological Innovation,
Entrepreneurship, and Strategic Management (TIES) Group at the MIT Sloan
School of Management; I greatly appreciate their hospitality.

\section*{Use of generative AI}

I used LLMs---principally GPT-6.3 Astra---to help develop, check, and
refine the argument, as well as to assist with related analysis and
synthesis. In particular, GPT-6.3 Astra identified the first breakthrough
towards the proof of Baek's conjecture~\cite[Conjecture~5]{Baek2025}, and
constructed all of the specific examples and figures used in the text.
Gemini 4 Neon\footnote{Accessed in part via Poe with the support of Quora,
where I am an advisor.} was particularly helpful in refining my geometric
intuition for the problem. I have also used used Lor to explore some
further extensions and variations.

The choice of problem, high-level approach, and final written form are my
own; and of course any errors or omissions remain my responsibility.


\end{document}